\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[round,authoryear]{natbib}
\usepackage[hidelinks,hypertexnames=false,hyperfootnotes=false,pdftitle={The Computational Limits of EFX for Goods and Chores: No FPTAS Unless P = NP},pdfauthor={Tohid Atashbar}]{hyperref}
\makeatletter\g@addto@macro\UrlBreaks{\do\_\do\-}\makeatother
\newcommand{\AIsystems}{three AI systems, \mbox{Astra~6.3} (OpenAI), and \mbox{Claude Fable~5.2} and \mbox{Claude Opus~5.6} (Anthropic)}
\DeclareTextCommand{\k}{OT1}[1]{{\fontencoding{T1}\fontfamily{lmr}\selectfont\k{#1}}}  % ogonek in a name of the references
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}
\theoremstyle{plain}

\newcommand{\Pclass}{\mathrm{P}}
\newcommand{\NP}{\mathrm{NP}}
\newcommand{\one}{\mathbf 1}
\newcommand{\prog}[1]{\expandafter\nolinkurl\expandafter{\detokenize{#1}}}  % program paths

\let\olditemize\itemize\renewcommand{\itemize}{\olditemize\setlength{\itemsep}{1pt}}
\let\oldenumerate\enumerate\renewcommand{\enumerate}{\oldenumerate\setlength{\itemsep}{1pt}}
\makeatletter   % title footnote marks: *, dagger, double dagger
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\title{\vspace{-3em}The Computational Limits of EFX for Goods and Chores:\\ No FPTAS Unless P = NP}
\author{Tohid Atashbar\thanks{ORCID 0009-0006-9907-2777. The views expressed in this paper are those of the
author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version 1.0, 31 December 2026\\[1.2ex] {\normalsize This is ongoing work. For the most recent version, check}\\ {\normalsize\url{https://github.com/tatashbar/computational-limits-of-efx-goods-and-chores}.}}

\begin{document}
\lefthyphenmin=2 \righthyphenmin=3
\maketitle

\begin{abstract}
\noindent
An allocation is envy-free up to any item (EFX) if no agent envies another once any item is removed, from the other agent's bundle for goods and from her own for chores. For chores with positive additive costs, deciding whether a complete EFX allocation exists is strongly NP-complete, even with at most five cost values. So there is no fully polynomial-time approximation scheme (FPTAS) for the smallest factor by which EFX must be relaxed, unless P = NP. For goods, we ask whether EFX can attain the largest value for the worst-off agent. Earlier work of the author shows this to be strongly NP-complete with 9N-6 goods for N agents. We show it already for 2N goods, when this optimum is the common value H of one favorite good. For 2N goods ranked alike and worth at least H/3 each, an optimal allocation can be made EFX without loss; just below, the problem is hard. Counting EFX allocations is \#P-complete even for identical valuations, and approximate counting and nearly uniform sampling are impossible in polynomial time unless RP = NP. We claim nothing about the existence of EFX for additive goods. The results have not yet been peer reviewed.
\end{abstract}

\noindent\textbf{JEL:} C63, D63. \quad \textbf{Keywords:} fair division, indivisible goods and chores, envy-freeness up to any item, EFX, additive valuations, egalitarian welfare, strong NP-completeness, approximation schemes, counting complexity.

\section{Introduction}\label{sec:intro}

A finite set of indivisible items must be divided among agents. The items are all goods, which the agents like, or all chores, which cost them something. An allocation is \emph{envy-free up to any item} (EFX) if no agent envies another agent once any single item is taken away. For goods the item is taken from the bundle of the other agent. For chores it is taken from the agent's own bundle. We ask what can be computed about EFX allocations when every item must be assigned and all values and costs are additive and positive.

\subsection{Results}

\paragraph{Chores.} The main result of the text concerns chores. EFX allocations of chores do not always exist, and we ask how hard it is to decide whether one exists.
\begin{itemize}
\item \emph{Strong NP-completeness} (Theorem~\ref{thm:strong}). Deciding whether a complete EFX allocation exists is strongly NP-complete for strictly positive additive costs. This holds even if the whole cost matrix uses at most five common positive integer values.
\item \emph{No FPTAS} (Corollary~\ref{cor:approx}). Unless $\Pclass=\NP$, there is no fully polynomial-time approximation scheme (FPTAS) for the smallest factor by which the EFX conditions must be relaxed.
\item \emph{Fixed number of agents} (Theorems~\ref{thm:fixed} and~\ref{thm:count}). For every fixed $n\ge4$ the decision is NP-complete already with two cost types, and it has a pseudo-polynomial algorithm. Counting the EFX allocations is \#P-complete. These two results were already in the author's public record and are given here with proofs for completeness.
\end{itemize}

\paragraph{Goods.} For goods we do not ask whether an EFX allocation exists. We ask whether EFX can be combined with the best possible value for the agent who is worst off, the \emph{egalitarian optimum}. One good is the favorite of every agent, and it has the same value $H$ for all of them.
\begin{itemize}
\item \emph{Hardness already with $2N$ goods} (Theorem~\ref{thm:goods}, Corollary~\ref{cor:goodsfptas}). For $N$ agents and $2N$ goods, when the egalitarian optimum is $H$, it is strongly NP-complete to decide whether an EFX allocation attains the optimum $H$. An earlier theorem of the author shows such hardness with $9N-6$ goods, and the absence of an FPTAS follows from it too; see Section~\ref{sec:goodsmodel}.
\item \emph{The first number of goods with a conflict} (Corollary~\ref{cor:stock}). With at most $2N-1$ goods, every allocation that gives each agent at least $H$ is EFX. For every $N\ge3$ the conflict begins at $2N$ goods.
\item \emph{A threshold at one third} (Theorem~\ref{thm:band}). Let there be $2N$ goods, and let all agents rank them in the same order. If every good other than the favorite is worth at least $H/3$ to everybody, any given allocation that attains $H$ can be changed into an EFX allocation that attains $H$. Just below $H/3$ the problem is strongly NP-complete.
\item \emph{The value $H$ itself with $2N-1$ goods} (Theorem~\ref{thm:minstock}). There it is strongly NP-complete to decide whether every agent can receive at least $H$, with or without EFX.
\item \emph{Counting, and a case that is easier} (Theorems~\ref{thm:goodscount} and~\ref{thm:few}). Counting the EFX allocations that attain $H$ is \#P-complete. If the number of different valuations and the excess of goods over $2N-1$ are fixed, a randomized polynomial-time algorithm decides whether such an allocation exists. If all agents but a fixed number have the same valuation, there is a deterministic one.
\end{itemize}

\paragraph{Identical valuations.} If all agents have the same valuation, an EFX allocation is easy to find. We ask how many there are. The answers are the same for goods and for chores.
\begin{itemize}
\item \emph{Exact counting} (Theorem~\ref{thm:idcount}). Counting the EFX allocations is \#P-complete, for every fixed number $n\ge2$ of agents, and with polynomially bounded values if the number of agents is part of the input.
\item \emph{Approximate counting and sampling} (Theorems~\ref{thm:idapprox} and~\ref{thm:idsample}). Unless $\mathrm{RP}=\NP$, no randomized polynomial-time algorithm approximates the number within any fixed factor, and none samples the EFX allocations nearly uniformly.
\item \emph{Cases in which the count can be computed} (Proposition~\ref{prop:tractable}).
\end{itemize}

\subsection{The ideas of the main proofs}

\paragraph{Chores.} We reduce from Set Cover. The instance has one \emph{giant} chore fewer than there are agents. In every EFX allocation the giants go to different agents, so exactly one bundle has no giant. This bundle must contain most of a large stock of small \emph{dummy} chores and at most $K$ of the chores that stand for the sets. For each element of the universe there are two identical agents. At least one of them holds a giant, and she accepts the bundle without a giant only if it contains a set that covers her element. So the sets in this bundle form a cover.

\paragraph{Goods.} We reduce from Numerical Three-Dimensional Matching: numbers from three lists are to be grouped into triples with a given sum. Two lists become goods and the third list becomes agents. There are two further agents, the \emph{guards}. If everybody receives at least $H$, one guard has the favorite good alone and the other has three \emph{trigger} goods. The remaining agents receive pairs of goods. They accept the three triggers, with one of them removed, only if their own pair has a second, higher value. It has this value exactly if its two numbers and the number of the agent reach the given sum. So EFX on top of the value $H$ encodes the matching.

\paragraph{The threshold.} Let there be $2N$ goods. If every good is worth at least $H/3$, any three goods are worth at least $H$. So the only bundle with three goods can be filled with the three least valuable ones. After that only the owner of the favorite good can object. One exchange of two bundles, or a new pairing of the goods, removes this last objection.

\paragraph{Counting.} For identical valuations we add many small items of value one. They can be spread evenly only if all bundles were worth exactly the same before. So nearly all EFX allocations come from divisions of the original items into equal bundles. Counting such divisions is hard, and it is already NP-hard to decide whether one exists. The second fact gives the results on approximation and sampling.

\subsection{Relation to the author's earlier texts}\label{sec:own}

The author's public record \citep{Atashbar11} is a longer text in six parts on EFX for goods and chores. Chapter~73 of Part~VI has Theorems~\ref{thm:fixed} and~\ref{thm:count}, and says there that strong hardness for chores is not proved. The present text adds Theorem~\ref{thm:strong} and Corollary~\ref{cor:approx}. A later version of the record prints them too.

Earlier parts of the record contain the following related results on goods: strong NP-completeness of EFX with exact maximin shares (Theorem~V.58.2), the numbers of goods for which the value of a common favorite can be kept under EFX (Theorems~VI.78.1, VI.78.2 and VI.78.4), strong NP-completeness of EFX with two goods for each agent (Theorem~II.12.1), and \#P-completeness of counting EFX allocations for agents with capped demand (Theorem~IV.46.3). For chores it has the count of Theorem~VI.73.2.

Theorem~V.58.2 is the closest to our main theorem for goods. What this text adds to it is the small number of $2N$ goods, the favorite good whose value is the optimum, the first number of goods with a conflict, and the threshold $H/3$. The details are in Section~\ref{sec:goodsmodel}.

Another text of the author \citep{Atashbar3} has exact certificates for the existence of EFX allocations with three types of goods and a bounded number of goods.

\subsection{Earlier work}

\paragraph{Chores: existence, and the frame of the construction.} EFX allocations of chores exist for additive costs in several special cases, for example when there are at most $2n$ chores \citep{KMS}. In general they need not exist: \citet{HT} give, for every number of agents $n\ge4$, an instance with positive additive costs, three cost values and two types of agents that has no EFX allocation. They do not treat the complexity of deciding existence.

The frame of our construction is that of \citet[Section~3]{HT}. They use $n-1$ large chores, which must go to different agents, and at least two agents of each type, so that the one bundle without a large chore must cost every agent at least as much as a large chore. We add set chores, dummy chores and a test type of agent, so that such a bundle exists exactly when the Set Cover instance has a solution.

\paragraph{Chores: hardness in neighboring models.} Deciding the existence of an EFX allocation is known to be hard in neighboring models.
\begin{itemize}
\item \citet{HMW} prove NP-completeness for mixtures of goods and chores under lexicographic preferences, and hence hardness for additive preferences with mixed items.
\item \citet{LiEtAl} prove NP-completeness for a strong form of EFX with goods and chores on graphs, also for additive valuations.
\item For chores alone, \citet{CS} prove NP-completeness for three agents and strong NP-hardness for any number of agents, with superadditive costs.
\item \citet{HK} prove that it is NP-complete to decide whether chores on a multigraph have an EFX orientation, with additive costs. In an orientation each chore may go only to an endpoint of its edge, and it costs nothing to all other agents.
\end{itemize}
In our problem every agent may receive every chore, and every cost is positive and additive. Hardness of orientations does not carry over directly. The instances of Hsu and King have two agents, and for two agents an unrestricted EFX allocation always exists. We impose no limit on the size of a bundle and no Pareto condition.

\paragraph{Goods: EFX together with a welfare goal.} \citet[Theorem~9]{MisraSethia} prove that it is NP-hard to decide whether an EFX allocation gives every agent at least a given number; see also \citet[Theorem~2.13]{Sethia}. In their instances every good has positive value for at most two agents, and values may be zero. There it is already hard to reach this number without EFX. In our main theorem for goods an allocation that reaches the number is given, and all values are positive.

\citet{LimNeohTeh} study whether EFX can attain the largest generalized-mean welfare, with a parameter $p$, when the number $c=m-n$ of surplus goods over agents is small. For $0<p\le1$ this is NP-hard already with few surplus goods (Theorem~3.1 there). For every fixed $p\le0$ and every fixed $c$, they decide in time $(n+m)^{O(c)}$ whether an EFX allocation attains the global optimum, if this optimum is positive (Theorem~6.2 there). For $p\le0$ and $1\le c\le3$ the best EFX allocation is found in polynomial time (Theorem~3.5 there). The smallest value of an agent is the limit $p\to-\infty$. In our instances the surplus is $N$, so it grows with the number of agents.

For the sum of the values the corresponding question was answered before: it is strongly NP-complete to decide whether an allocation with the largest total value can be EFX \citep[Remark~4.2]{AHMS}. There a largest total is easy to attain, and the difficulty comes from EFX, as in our theorem.

The largest smallest value of an allocation of goods is hard to compute even without EFX; see \citet{BezakovaDani} and the overview in \citet[Section~1.1]{VuEtAl}.
For identical valuations there is no conflict: the leximin++ allocation is EFX and has the largest smallest value \citep[Theorem~4.2]{PR}.

\paragraph{Counting.} \citet[Theorem~3.3]{NeohTeh} show that counting the EFX allocations of goods is \#P-complete. Our method for identical valuations develops theirs; Section~\ref{sec:identical} says how.

\subsection{Order of the text}

Sections~\ref{sec:model} to~\ref{sec:count} treat chores. Section~\ref{sec:model} gives the model and the statements. Section~\ref{sec:strong} proves Theorem~\ref{thm:strong}, with a small worked example in Section~\ref{sec:example}. Section~\ref{sec:fptas} proves Corollary~\ref{cor:approx}. Sections~\ref{sec:fixed} and~\ref{sec:count} treat a fixed number of agents.

Sections~\ref{sec:goodsmodel} to~\ref{sec:few} treat goods, with the model and the statements in Section~\ref{sec:goodsmodel} and a worked example in Section~\ref{sec:goodsexample}. Sections~\ref{sec:identical} to~\ref{sec:tractable} treat identical valuations. Each of the three parts has its own notation.

Section~\ref{sec:scope} collects the results in a table and says what they do not cover. Section~\ref{sec:programs} says what the programs check.

\section{Chores: model and results}\label{sec:model}

In this section and the next four all items are chores. There are $n$ agents $1,\dots,n$ and a finite set $G$ of chores, which are distinct objects even if their costs agree. Agent $i$ has the cost $c_i(S)=\sum_{g\in S}c_i(g)$ for a bundle $S$, where every $c_i(g)$ is a positive integer. A \emph{complete allocation} is a partition $A=(A_1,\dots,A_n)$ of $G$ in which $A_i$ goes to agent $i$. Bundles may be empty.

The allocation $A$ is \emph{EFX} if, for all agents $i\ne j$ and every chore $g\in A_i$, we have $c_i(A_i\setminus\{g\})\le c_i(A_j)$. An agent with an empty bundle envies nobody.

The \emph{trimmed cost} of a bundle is its cost after the deletion of its cheapest chore:
\[
 \tau_i(S)=
 \begin{cases}
 c_i(S)-\min_{g\in S}c_i(g),&S\ne\varnothing,\\
 0,&S=\varnothing.
 \end{cases}
\]
The deletion of the cheapest chore leaves the largest remaining cost. So $A$ is EFX exactly if
\begin{equation}\label{eq:efx}
 \tau_i(A_i)\le c_i(A_j)\qquad\text{for all } i,j .
\end{equation}
The case $i=j$ always holds. The input is the cost matrix, with its integers written in binary.

\begin{theorem}[Strong NP-completeness]\label{thm:strong}
Deciding whether a complete EFX allocation exists for strictly positive additive chore costs is strongly NP-complete. Hardness holds even if the entire cost matrix uses at most five common positive integer values.
\end{theorem}

Strong hardness means here that the costs in the reduction are polynomially bounded. So the problem remains hard if the costs are written in unary. The five values may differ from one instance to another. The theorem does not say that the problem is hard for five numbers that are fixed once and for all.

\begin{corollary}[No FPTAS]\label{cor:approx}
For the objective
\[
 \alpha^\star=\min_A\max\left(1,\max_{i,j}\frac{\tau_i(A_i)}{c_i(A_j)}\right),
\]
there is no FPTAS unless $\Pclass=\NP$, even for the five-valued instances of Theorem~\ref{thm:strong} with at least as many chores as agents.
\end{corollary}

Here a positive numerator with the denominator zero gives $+\infty$, and $0/0$ imposes no restriction. Smaller factors are better, and $\alpha^\star=1$ exactly if an EFX allocation exists. 

An FPTAS for $\alpha^\star$ is an algorithm that receives an instance and a rational $\varepsilon>0$, runs in time polynomial in the input length and in $1/\varepsilon$, and returns an allocation whose factor $\max(1,\max_{i,j}\tau_i(A_i)/c_i(A_j))$ is at most $(1+\varepsilon)\alpha^\star$.

\begin{theorem}[Fixed number of agents]\label{thm:fixed}
For each fixed $n\ge4$, the same decision problem is NP-complete, already with two distinct types of agents, of which one has $2$ agents and the other $n-2$. It admits a pseudo-polynomial algorithm for fixed $n$. Thus the hardness is weak unless $\Pclass=\NP$.
\end{theorem}

The instances of \citet{HT} without an EFX allocation also begin at four agents and use two types of agents. For three agents the existence question for additive costs is open \citep[Section~6]{HT}.

\begin{theorem}[Counting]\label{thm:count}
For each fixed $n\ge4$, counting the complete EFX allocations is \#P-complete under polynomial-time metric reductions, already with two types of agents, of which one has $2$ agents and the other $n-2$. Agents are labeled, and chores of equal cost count as different objects.
\end{theorem}

\paragraph{Metric reductions.} A \emph{metric reduction} from a counting problem $f$ to a counting problem $f'$ consists of two polynomial-time computable functions $\alpha$ and $\beta$ with
\[
 f(x)=\beta\bigl(x,f'(\alpha(x))\bigr)\qquad\text{for every input }x .
\]
So one value of $f'$ is asked for, and one may compute with the answer. Metric reductions can be composed. A problem is \#P-complete under metric reductions if it is in \#P and every problem in \#P has a metric reduction to it. In this text the reductions divide the returned number by a known integer, or take the integer part of such a quotient. They are not parsimonious, which would mean that the two numbers are equal.

Counting the perfect matchings of a bipartite graph is \#P-complete in this sense \citep{Valiant}: the proof in \citet[Section~9.2 of the draft, Theorem~9.8]{AroraBarak} recovers the number of satisfying assignments of a formula from one permanent of a $0$-$1$ matrix. We use this fact in Sections~\ref{sec:goodscount} and~\ref{sec:idexact}.

\paragraph{Membership in NP.} Both decision problems are in NP. The certificate is the allocation itself, which names one owner for each chore. To check it, we compute the $n^2$ sums $c_i(A_j)$ and the least cost in each own bundle, and we test the $n^2$ inequalities $\tau_i(A_i)\le c_i(A_j)$. This takes polynomial time in the length of the binary input.

\section{Chores: strong NP-hardness by a reduction from Set Cover}\label{sec:strong}

\subsection{Road map}\label{sec:map}

The input of Set Cover is a universe $U$, a list of subsets of $U$ and a budget $K$. The question is whether at most $K$ of the sets cover $U$. This problem is NP-complete \citep[Main Theorem, problem~6]{Karp}. We build an instance with the following chores and agents.
\begin{itemize}
\item \emph{Chores:} one \emph{set chore} for every set, many identical \emph{dummy chores}, and $n-1$ identical expensive \emph{giant chores}.
\item \emph{Agents:} two agents for every element of $U$, two \emph{dummy-test} agents and one \emph{special} agent. Further copies of an element agent fill the remaining places.
\end{itemize}
If a cover exists, the special agent takes all dummies and the $K$ sets of the cover, and every other agent takes one giant and one further set chore. Section~\ref{sec:yes} shows that this is EFX. Conversely, let any EFX allocation be given. We argue in five steps.
\begin{enumerate}
\item No agent has two giants. So exactly one bundle $W$ has no giant (Section~\ref{sec:giants}).
\item Every holder of a giant has at least one further chore. So every type that occurs twice finds $W$ at least as costly as a giant (Section~\ref{sec:extra}).
\item For the dummy-test agents this means that $W$ contains nearly all dummies. It also follows that $W$ does not belong to a dummy-test agent (Section~\ref{sec:dummytest}).
\item $W$ contains at most $K$ set chores (Section~\ref{sec:quota}).
\item For the element agents, step~2 then means that the sets in $W$ cover $U$ (Section~\ref{sec:quota}).
\end{enumerate}

\subsection{Construction}\label{sec:construction}

Take a Set Cover instance with a nonempty universe $U$, $t=|U|\ge1$, a list of $m_0$ sets, and a budget $1\le K\le m_0$. The other cases are decided directly: the answer is yes if $U=\varnothing$, it is no if $K=0$ and $U\ne\varnothing$, and for $K>m_0$ we only test whether the union of all sets is $U$.

\paragraph{Padding.} Add empty sets to the list until its size is
\[
 m=\max(m_0,\,K+2t+2),\qquad\text{so that}\qquad m-K\ge2t+2 .
\]
Since $K\le m_0$, we have $m\le m_0+2t+2$, and the padded list has polynomial length. The padding does not change the answer. Also, a cover with at most $K$ sets can be enlarged to exactly $K$ distinct entries of the list. So we may ask for a cover with exactly $K$ entries.

\paragraph{Parameters.} The number of agents and the numbers of giants and dummies are
\[
 n=m-K+1,\qquad g=n-1=m-K,\qquad d=m(M+1)+2n+10,
\]
and the costs are built from
\[
 M=4m+4n+10,\qquad H=d+KM+1,\qquad D_0=d-n+2,\qquad H_D=D_0M-(m+2).
\]
The number $H$ is chosen such that $d$ dummies and $K$ sets cost exactly $H-1$ for an element agent if none of the sets contains her element. The number $D_0$ is the number of dummies that $W$ must contain.

\paragraph{Chores and agents.} There are $m$ set chores, one for each entry of the padded list, $d$ dummy chores and $g$ giant chores. There are
\begin{itemize}
\item two agents of \emph{element type} $e$ for each $e\in U$,
\item two \emph{dummy-test} agents, of type $D$,
\item one \emph{special} agent, of type $S$,
\item $n-2t-3$ further agents, all copies of one element type, which may be any of them.
\end{itemize}
The last number is not negative, since $n\ge2t+3$. Table~\ref{tab:costs} gives the costs.

\begin{table}[ht]
\centering
\caption{Costs of one chore in the reduction from Set Cover. The symbol $\one_{\{e\in F\}}$ is $1$ if the set $F$ contains $e$, and $0$ otherwise.}\label{tab:costs}
\begin{tabular}{lccc}
\toprule
type of agent & dummy chore & set chore $F$ & giant chore\\
\midrule
element $e$ & $1$ & $M+\one_{\{e\in F\}}$ & $H$\\
special $S$ & $1$ & $M$ & $H$\\
dummy-test $D$ & $M$ & $1$ & $H_D$\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{The five cost values, and their sizes in the example of Section~\ref{sec:example}.}\label{tab:values}
\begin{tabular}{lp{.62\linewidth}r}
\toprule
value & where it occurs & example\\
\midrule
$1$ & a dummy for element and special agents; a set for dummy-test agents & $1$\\
$M$ & a set for the special agent, and for an element agent whose element is not in it; a dummy for dummy-test agents & $66$\\
$M+1$ & a set for an element agent whose element is in it & $67$\\
$H$ & a giant for element and special agents & $560$\\
$H_D$ & a giant for dummy-test agents & $32\,199$\\
\bottomrule
\end{tabular}
\end{table}

So at most five cost values occur: $1$, $M$, $M+1$, $H$ and $H_D$ (Table~\ref{tab:values}). All are positive integers. Since $n\le m$, we have $M\le8m+14$, $d=O(m^2)$, and both $H$ and $H_D$ are at most $O(m^3)$. There are $m+d+n-1=O(m^2)$ chores. So the explicit cost matrix has polynomial length even when its entries are written in unary. For every agent a giant costs strictly more than any chore that is not a giant.

\paragraph{What we use about the parameters.} The following inequalities are read off from the definitions:
\begin{equation}\label{eq:param}
 M>2m+2,\qquad M>n,\qquad M-2n+2>0,\qquad d+m(M+1)<2d,\qquad H>d,\qquad D_0>0 .
\end{equation}

\subsection{A worked example}\label{sec:example}

Let $U=\{1,2\}$, let the sets be $F_1=\{1\}$, $F_2=\{2\}$, $F_3=\{1,2\}$, and let $K=1$. Here $t=2$ and $m_0=3$. The condition $m-K\ge6$ requires four empty sets, so $m=7$. The parameters are
\[
 n=7,\quad g=6,\quad M=66,\quad d=493,\quad D_0=488,\quad H=560,\quad H_D=32\,199 .
\]
There are two agents for element~$1$, two for element~$2$, two dummy-test agents and the special agent. No further copies are needed.

\paragraph{A cover.} The set $F_3$ covers $U$. The special agent takes $W$, which consists of $F_3$ and all $493$ dummies. Each of the other six agents takes one giant and one of the other six sets. We compare trimmed costs with the costs of the other bundles.
\begin{itemize}
\item For both element types $W$ costs $493+67=560=H$. This is just enough: the trimmed cost of an element agent is the cost of her giant, $560$.
\item For the dummy-test agents $W$ costs $493\cdot66+1=32\,539$, which is more than $H_D=32\,199$.
\item For the special agent the trimmed cost of $W$ is $493+66-1=558$, and every other bundle costs $560+66=626$.
\end{itemize}
So the allocation is EFX.

\paragraph{No cover.} Replace $F_3$ in $W$ by $F_1=\{1\}$, which does not contain $2$. For the agents of element~$2$ the bundle $W$ now costs $493+66=559$. This is one unit less than the trimmed cost $560$ of their own bundles, so the allocation is not EFX. This gap of one unit is what encodes the cover.

\subsection{A cover gives an EFX allocation}\label{sec:yes}

Let a cover with exactly $K$ set chores be given. The special agent receives the bundle $W$ that contains these $K$ chores and all $d$ dummies. Every other agent receives one giant and one of the remaining $m-K=g$ set chores. This uses every chore. We check \eqref{eq:efx}.

\paragraph{Holders of a giant, compared with each other.} Each of these agents holds one giant and one set chore. The set chore is the cheaper of the two, so her trimmed cost is exactly the cost of her giant, and every other bundle with a giant costs her at least that much. None of them is the special agent, so it remains to compare the element and dummy-test agents with $W$.

\paragraph{Holders of a giant, compared with $W$.} For an agent of element type $e$, at least one set in $W$ contains $e$. So
\[
 c_e(W)=d+KM+\#\{F\in W:e\in F\}\ge d+KM+1=H .
\]
For a dummy-test agent,
\[
 c_D(W)=dM+K=H_D+(n-2)M+m+K+2>H_D .
\]

\paragraph{The special agent.} Her cheapest chore is a dummy. Her trimmed cost is $d+KM-1$, and every other bundle costs her $H+M$, which is more.

Thus the allocation is EFX.

\subsection{Converse, step 1: the giants are separated}\label{sec:giants}

From here on, let a complete EFX allocation be given. Call every chore that is not a giant \emph{rare}. Write $H_i$ for the cost of a giant for agent $i$, so $H_i=H$ or $H_i=H_D$.

\paragraph{All rare chores together cost less than two giants.} For an element agent or the special agent they cost at most $d+m(M+1)<2d<2H$. For a dummy-test agent they cost $dM+m$, and
\[
 2H_D-(dM+m)=(d-2n+4)M-3m-4>0 .
\]
There are $n-1$ giants. So for every agent $i$ all chores together cost strictly less than $(n+1)H_i$.

\paragraph{No agent has two giants.} Suppose that agent $i$ has at least two giants. Then her cost is at least $2H_i$. Her trimmed cost is at least $H_i$, since at least one giant remains after the deletion. By \eqref{eq:efx} each of the other $n-1$ bundles costs her at least $H_i$. So all chores together cost her at least $(n+1)H_i$, which is impossible.

Hence the $n-1$ giants are with different agents, and exactly one bundle has no giant. Call it $W$. Let $d_W$ be the number of dummies and $a_W$ the number of set chores in $W$.

\subsection{Converse, step 2: every holder of a giant has a further chore}\label{sec:extra}

Suppose that some agent has one giant and nothing else. We call this bundle a \emph{bare giant} and derive a contradiction.

\paragraph{Then $W$ is large.} Every other holder of a giant has at most one rare chore. With two or more of them, the deletion of one would leave a giant and a further chore of positive cost, and this costs her more than the bare giant. There are $n-2$ other holders. So at most $n-2$ rare chores are outside $W$, and
\[
 d_W\ge d-n+2=D_0,\qquad a_W\ge m-n+2=K+1 .
\]
Both lower bounds are positive. So $W$ contains a dummy and a set chore.

\paragraph{Then the owner of $W$ envies the bare giant.} If she is an element agent or the special agent, her cheapest chore is a dummy of cost $1$. Her trimmed cost is at least
\[
 D_0+(K+1)M-1=H+(M-n)>H .
\]
If she is a dummy-test agent, her cheapest chore is a set of cost $1$, and her trimmed cost is at least
\[
 D_0M+(K+1)-1=D_0M+K>H_D .
\]
In both cases her trimmed cost is larger than the cost of the bare giant. This contradicts \eqref{eq:efx}.

\paragraph{Consequence.} Every holder of a giant has a further chore, which is cheaper than the giant, and her trimmed cost is at least the cost of her giant. Only the owner of $W$ holds no giant. Every element type and the dummy-test type has at least two agents, so at least one agent of each of these types holds a giant. Comparing her with $W$ gives
\begin{equation}\label{eq:lower}
 c_e(W)\ge H\quad(e\in U),\qquad c_D(W)\ge H_D .
\end{equation}

\subsection{Converse, step 3: the dummy-test comparison}\label{sec:dummytest}

\paragraph{$W$ has at least $D_0$ dummies.} If $d_W\le D_0-1$, then for the dummy-test agents
\[
 c_D(W)=d_WM+a_W\le(D_0-1)M+m<H_D ,
\]
where the last inequality is $M>2m+2$. This contradicts \eqref{eq:lower}. So $d_W\ge D_0$.

\paragraph{$W$ has a set chore.} Otherwise $c_e(W)\le d<H$, which contradicts \eqref{eq:lower}. So $a_W\ge1$.

\paragraph{$W$ does not belong to a dummy-test agent.} Suppose it does. Her cheapest chore is a set of cost $1$, so her trimmed cost is
\[
 d_WM+a_W-1\ge D_0M .
\]
At most $d-D_0=n-2$ dummies are outside $W$, and $n-1$ other bundles have a giant. So one of these bundles contains no dummy. It has one giant and at most $m$ set chores, and it costs a dummy-test agent at most
\[
 H_D+m=D_0M-2 .
\]
This is less than her trimmed cost and contradicts \eqref{eq:efx}.

So $W$ belongs to an element agent or to the special agent. For her the cheapest chore in $W$ is a dummy of cost $1$.

\subsection{Converse, steps 4 and 5: the quota and the cover}\label{sec:quota}

\paragraph{$W$ has at most $K$ set chores.} Suppose that $a_W\ge K+1$. Then at most $m-K-1=n-2$ set chores are outside $W$. So one of the $n-1$ bundles with a giant contains no set chore. It has one giant and at most $d-d_W\le n-2$ dummies. For the owner of $W$ it costs at most
\[
 H+(d-d_W)\le d+KM+1+(n-2) .
\]
The trimmed cost of $W$ for its owner is at least
\[
 D_0+(K+1)M-1=d+KM+M-n+1 .
\]
This is larger by at least $M-2n+2>0$, which contradicts \eqref{eq:efx}. So $a_W\le K$.

\paragraph{The sets in $W$ cover $U$.} Suppose that no set in $W$ contains the element $e$. Then every set chore in $W$ costs exactly $M$ for the agents of type $e$, and
\[
 c_e(W)=d_W+a_WM\le d+KM<H .
\]
This contradicts \eqref{eq:lower}. Hence the at most $K$ sets in $W$ cover every element. We discard the empty sets that were added by the padding and obtain a solution of the original Set Cover instance.

\begin{proof}[Proof of Theorem~\ref{thm:strong}]
By Sections~\ref{sec:yes} to~\ref{sec:quota} the constructed instance has a complete EFX allocation if and only if the Set Cover instance has a cover with at most $K$ sets. The construction takes polynomial time, and the costs and the number of chores are polynomially bounded. At most five cost values occur. Membership in NP was shown in Section~\ref{sec:model}.
\end{proof}

\section{Chores: no fully polynomial-time approximation scheme}\label{sec:fptas}

The idea is short. All costs of the instances above are polynomially bounded integers. So if an EFX condition fails, it fails by a factor that is not too close to $1$. An FPTAS with a small enough $\varepsilon$ would see the difference.

\begin{proof}[Proof of Corollary~\ref{cor:approx}]
Take the instances of Section~\ref{sec:construction}, and let $C_{\max}=\max_ic_i(G)$. This number is polynomially bounded. There are more chores than agents, so some allocation has no empty bundle, and $\alpha^\star$ is finite.

\paragraph{The gap.} If an EFX allocation exists, then $\alpha^\star=1$. Suppose that none exists. Then every allocation $A$ violates at least one of the inequalities \eqref{eq:efx}, say the one for $i$ and $j$. If $c_i(A_j)>0$, both sides are integers, so $\tau_i(A_i)\ge c_i(A_j)+1$ and
\[
 \frac{\tau_i(A_i)}{c_i(A_j)}\ge1+\frac{1}{c_i(A_j)}\ge1+\frac{1}{C_{\max}} .
\]
If $c_i(A_j)=0$, the numerator is positive and the ratio is infinite, so the same lower bound holds. Hence every allocation has a factor of at least $1+1/C_{\max}$.

\paragraph{The use of an FPTAS.} Suppose there is an FPTAS and run it with $\varepsilon=1/(2C_{\max})$. Since $1/\varepsilon=2C_{\max}$ is polynomially bounded, the run takes polynomial time. If an EFX allocation exists, the returned allocation has a factor of at most $1+\varepsilon<1+1/C_{\max}$. If none exists, every allocation has a factor of at least $1+1/C_{\max}$. The returned factor therefore decides the instance. By Theorem~\ref{thm:strong} this gives $\Pclass=\NP$.
\end{proof}

The corollary does not exclude a polynomial-time approximation scheme (PTAS) or an approximation by a constant factor. Constant factors are in fact known: a $2$-EFX allocation always exists for additive chores \citep{GM}, and a $(3+\varepsilon)$-EFX allocation can be computed in polynomial time \citep{Mur,Qin}. In the other direction, there is an instance with four agents and ten chores in which every allocation has a factor of at least $11/10$ \citep{Qin}. Here an allocation is $\alpha$-EFX if its factor is at most $\alpha$.

\section{Chores: a fixed number of agents and two cost types}\label{sec:fixed}

This section proves Theorem~\ref{thm:fixed}. As said in Section~\ref{sec:intro}, the result is in Chapter~73 of \citet{Atashbar11}. The reduction is a different one and works for every fixed $n\ge4$ with two types of agents.

\subsection{Road map}

We reduce from PARTITION \citep[Main Theorem, problem~20]{Karp}: given positive integers, can they be divided into two parts with equal sums? There are again $n-1$ giants. The other chores are called rare. This time the costs are such that the giants \emph{cannot} be with different agents: one agent must have two of them. This leaves no slack. The rare chores must then be shared by two agents in two parts of equal cost, and each part contains exactly half of the data of PARTITION. The steps are:
\begin{enumerate}
\item the giants are not all with different agents (Section~\ref{sec:double});
\item an agent with two giants forces an exact partition (Section~\ref{sec:halves});
\item an exact partition gives an EFX allocation (Section~\ref{sec:yesfixed});
\item for fixed $n$ there is a pseudo-polynomial algorithm (Section~\ref{sec:dp}).
\end{enumerate}

\subsection{Construction}

Let $d_1,\dots,d_\ell$ be the positive integers of PARTITION and let $D$ be their sum. We assume that $D$ is even. If necessary we double all numbers, which does not change the answer. In this section and the next, $D$ always means this sum, and no longer a type of agents. Let
\begin{gather*}
 a=n-2\ge2,\qquad b=4a+4,\qquad c=2a,\\
 p=2D+1,\qquad q=(b+1)p+D+1,\qquad Q=10(c+D+1),\\
 H_A=\tfrac b2\,p+aq+\tfrac D2,\qquad H_B=(b-a)Q-(c+D+1).
\end{gather*}
There are two agents of type A and $a$ agents of type B. Table~\ref{tab:fixed} gives the chores.

\begin{table}[ht]
\centering
\caption{Chores and costs in the reduction from PARTITION.}\label{tab:fixed}
\begin{tabular}{lccc}
\toprule
chore & number & cost for type A & cost for type B\\
\midrule
giant & $n-1$ & $H_A$ & $H_B$\\
X & $b$ & $p$ & $Q$\\
Y & $c$ & $q$ & $1$\\
data chore $j$, $1\le j\le\ell$ & $1$ & $d_j$ & $d_j$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{What we use about the parameters.} We have $\frac b2=2a+2$, and
\begin{equation}\label{eq:fixedparam}
 p>\tfrac32D,\qquad q>\tfrac b2\,p+\tfrac D2,\qquad Q>2(c+D)+1 .
\end{equation}
Every rare chore has a positive cost that is less than the cost of a giant, for both types. All rare chores together cost
\[
 bp+cq+D=2H_A\ \text{ for type A},\qquad bQ+c+D<2H_B\ \text{ for type B},
\]
where the inequality holds because $(b-2a)Q>3(c+D)+2$. So all chores together cost exactly $(n+1)H_A$ for type A and less than $(n+1)H_B$ for type B.

\subsection{Some agent has two giants}\label{sec:double}

Let an EFX allocation be given.

\paragraph{No agent of type B has two or more giants.} Her cost would be at least $2H_B$ and her trimmed cost at least $H_B$, so each of the other $n-1$ bundles would cost her at least $H_B$. The total would be at least $(n+1)H_B$, which is more than all chores cost her.

\paragraph{No agent of type A has three or more giants.} Her cost would be at least $3H_A$ and her trimmed cost at least $2H_A$, so the total would be at least
\[
 3H_A+2(n-1)H_A>(n+1)H_A .
\]
This is more than all chores cost her.

It remains to show that the giants are not all with different agents. Suppose that they are. Then exactly one bundle $W$ contains rare chores only.

\paragraph{For both types $W$ costs at least as much as a giant.} Suppose that this fails for one type. This type has at least two agents, so one of them holds a giant. Her giant is bare, because with any further chore her trimmed cost would be at least the cost of a giant. Each of the remaining $a$ holders of a giant then has at most one rare chore, as in Section~\ref{sec:extra}. So $W$ contains at least $b-a$ chores X and at least $c-a=a$ chores Y.

If $W$ belongs to an agent of type A, her trimmed cost is at least
\[
 (b-a-1)p+aq>H_A ,
\]
since $b-a-1-\frac b2=a+1$ and $p>\frac D2$. If it belongs to an agent of type B, her trimmed cost is at least
\[
 (b-a)Q+a-1>H_B .
\]
In both cases the owner of $W$ violates \eqref{eq:efx} for the bare giant.

\paragraph{$W$ has many chores X and Y.} Let $W$ contain $x$ chores X, $y$ chores Y and data chores with the sum $z$. By the previous step,
\[
 xp+yq+z\ge H_A,\qquad xQ+y+z\ge H_B .
\]
The first inequality gives $y\ge a$, since $bp+(a-1)q+D<H_A$. The second gives $x\ge b-a$, since $(b-a-1)Q+c+D<H_B$. So at most $a$ chores X and at most $a$ chores Y are outside $W$. There are $a+1$ holders of a giant. So one of them has no X, and one of them has no Y.

\paragraph{$W$ does not belong to type B.} Suppose it does. A holder of a giant without X has a bundle that costs type B at most
\[
 H_B+c+D=(b-a)Q-1 .
\]
The cheapest chore in $W$ costs $1$, because $W$ contains a chore Y. After the deletion of one Y there remain at least $b-a$ chores X, so the trimmed cost of $W$ is at least $(b-a)Q$. This contradicts \eqref{eq:efx}.

\paragraph{$W$ does not belong to type A.} Suppose it does. A holder of a giant without Y has a bundle that costs type A at most $H_A+ap+D$. The trimmed cost of $W$ is at least $(b-a-1)p+aq$. The difference is at least
\[
 \Bigl(\tfrac b2-2a-1\Bigr)p-\tfrac32D=p-\tfrac32D>0 ,
\]
which again contradicts \eqref{eq:efx}. Thus the giants are not all with different agents.

\subsection{Two giants force an exact partition}\label{sec:halves}

By Section~\ref{sec:double} some agent of type A has exactly two giants.

\paragraph{She has nothing else.} With a further chore her trimmed cost would be at least $2H_A$, and the other bundles would have to cost her at least $2H_A$ each. But together they cost less than $(n-1)H_A$.

\paragraph{Every other bundle costs exactly $H_A$.} Her trimmed cost is $H_A$, so each of the other $n-1$ bundles costs her at least $H_A$. Together they cost her exactly $(n-1)H_A$. So each costs exactly $H_A$. So no other bundle is empty, none has two giants, and none has a giant together with another chore. Therefore the other $n-3$ giants are bare, and the remaining two bundles contain all rare chores. Each of these two costs $H_A$ for type A.

\paragraph{Each of the two bundles is an exact half.} Let one of them contain $x'$ chores X, $y'$ chores Y and data chores with the sum $z'$. Then
\[
 x'p+y'q+z'=\tfrac b2\,p+aq+\tfrac D2 .
\]
If $y'\ge a+1$, the left side is too large, because $q>\frac b2p+\frac D2$. If $y'\le a-1$, it is too small, because $bp+(a-1)q+D<H_A$. So $y'=a$, and
\[
 x'p+z'=\tfrac b2\,p+\tfrac D2 .
\]
Since $0\le z'\le D$ and $p>\frac D2$, this forces $x'=\frac b2$ and $z'=\frac D2$. The data chores in this bundle solve PARTITION.

\subsection{An exact partition gives an EFX allocation}\label{sec:yesfixed}

Let a part of the data with the sum $D/2$ be given. Divide the rare chores into two halves, each with $b/2$ chores X, $a$ chores Y and one part of the data. Give two giants and nothing else to one agent of type A. Give one half to the other agent of type A and the other half to an agent of type B. Each of the remaining $n-3$ agents of type B receives one giant.

\paragraph{Type A.} Each half costs $H_A$. So every bundle costs type A at least $H_A$. The agent with two giants has the trimmed cost $H_A$, and the agent with a half has the cost $H_A$. Both satisfy \eqref{eq:efx}.

\paragraph{Type B.} Each half costs
\[
 V_B=\tfrac b2\,Q+a+\tfrac D2<H_B ,
\]
because $H_B-V_B=\bigl(\frac b2-a\bigr)Q-(c+D+1)-a-\frac D2>0$. So every bundle costs type B at least $V_B$, and the agent with a half envies nobody. An agent with a single giant has the trimmed cost $0$.

So the allocation is EFX. All numbers have polynomial length in the binary input of PARTITION, and there are $O(n+\ell)$ chores. PARTITION is NP-complete \citep[Main Theorem, problem~20]{Karp}; the reductions given there produce positive integers. This proves the hardness in Theorem~\ref{thm:fixed}.

\subsection{A pseudo-polynomial algorithm}\label{sec:dp}

Let $L=|G|$ and $C_{\max}=\max_ic_i(G)$, and let $n$ be fixed. The algorithm guesses the cheapest chore of every agent and then keeps track of all possible costs.
\begin{enumerate}
\item For every agent name one chore as the cheapest chore of her bundle, or declare her bundle empty. There are at most $(L+1)^n$ choices. Go through all of them, and discard those that name the same chore for two agents.
\item For each choice, assign the named chores to their agents. Forbid that an agent receives a chore that is cheaper for her than her named chore. Forbid all chores for agents whose bundle is declared empty.
\item Go through the chores one by one. Record which vectors of the $n^2$ numbers $c_i(A_j)$ can occur. Each number lies between $0$ and $C_{\max}$, so there are at most $(C_{\max}+1)^{n^2}$ vectors. Each chore can go to at most $n$ agents.
\item At the end, test the inequalities \eqref{eq:efx} for every vector that can occur. The trimmed cost of an agent is her cost minus the cost of her named chore, or $0$ if her bundle is empty.
\end{enumerate}
Every allocation is covered by some choice, so the search is exhaustive. For fixed $n$ the running time is polynomial in $L$ and $C_{\max}$. So strong NP-hardness for a fixed number of agents would imply $\Pclass=\NP$. This completes the proof of Theorem~\ref{thm:fixed}.

\section{Chores: counting EFX allocations}\label{sec:count}

This section proves Theorem~\ref{thm:count}, which is also in Chapter~73 of \citet{Atashbar11}. The problem \#SUBSET SUM asks, for a list of positive integers and a target, how many subsets of the list have the target as their sum. Entries of the list count as distinct objects even if they are equal. We proceed in three steps. First we count the EFX allocations of the instance of Section~\ref{sec:fixed}. Then we recall why \#SUBSET SUM is \#P-complete. Last we reduce it to the counting of EFX allocations.

\paragraph{The number of EFX allocations.} Let $N(D/2)$ be the number of sets of data chores with the sum $D/2$. Chores are distinct objects, also if their costs agree. By Section~\ref{sec:halves}, in every EFX allocation exactly one agent of type A has two giants, two other agents share the rare chores in two halves, and every other giant is bare. Each such allocation arises from the following choices:
\begin{itemize}
\item the agent of type A with two giants, in $2$ ways, and her two giants, in $\binom{n-1}2$ ways;
\item the two agents who share the rare chores, in $\binom{n-1}2$ ways. They may be of either type;
\item the assignment of the other $n-3$ giants to the other $n-3$ agents, in $(n-3)!$ ways;
\item the half of the sharing agent with the smaller label, in $\binom b{b/2}\binom caN(D/2)$ ways. The other half is then determined.
\end{itemize}
Conversely, every choice gives an EFX allocation. The two agents who share the rare chores may be any two of the other $n-1$ agents: the second agent of type A and an agent of type B, or two agents of type B. Each half costs $H_A$ for type A and $V_B<H_B$ for type B. We check every agent.
\begin{itemize}
\item The agent with two giants has the trimmed cost $H_A$, and every bundle costs her at least $H_A$.
\item A sharing agent of type A has the full cost $H_A$, and one of type B has the full cost $V_B$. In each case no bundle costs her less.
\item An agent with a single giant has the trimmed cost $0$.
\end{itemize}
Different choices give different allocations. Hence the number of EFX allocations is exactly
\begin{equation}\label{eq:count}
 2\binom{n-1}{2}^{\!2}(n-3)!\,\binom{b}{b/2}\binom{c}{a}\,N(D/2).
\end{equation}

\paragraph{Why \#SUBSET SUM is \#P-complete.} We recall the reason. The problem \#3SAT asks for the number of satisfying assignments of a 3-CNF formula, in which every clause has at most three literals. It is \#P-complete \citep[Section~9.2 of the draft; its Theorem~9.7 proves this for \#SAT]{AroraBarak}. Take such a formula. A literal that occurs twice in a clause is written only once. Use decimal numbers with one digit for every variable and one for every clause.
\begin{itemize}
\item Every literal gives a number with a $1$ in the digit of its variable and a $1$ in the digit of every clause that contains it.
\item Every clause gives two further numbers, with a $1$ and a $2$ in its digit.
\item The target has a $1$ in every variable digit and a $4$ in every clause digit.
\end{itemize}
No carry occurs, since a clause digit has a sum of at most $6$ and a variable digit of at most $2$. A clause with one, two or three true literals needs the further amount $3$, $2$ or $1$, and each amount is obtained in exactly one way. With no true literal the amount $4$ cannot be obtained. So the subsets with the target sum correspond one to one to the satisfying assignments. Hence \#SUBSET SUM is \#P-hard, and it is in \#P because a subset is checked by one addition. See also \citet[Sections~4.1.1, 4.2.1 and~4.3.6]{Bartlett} for one-to-one reductions from satisfiability to formulas with three literals in every clause, and from there to SUBSET SUM.

\paragraph{The reduction from \#SUBSET SUM.} Let positive integers with the sum $s>0$ and a target $r\in[0,s]$ be given. Add two further labeled numbers,
\[
 2s-r\qquad\text{and}\qquad s+r .
\]
They have the sum $3s$, so the new total is $4s$ and half of it is $2s$. A subset with the sum $2s$ contains exactly one of the two further numbers: both together are too large, and the given numbers alone are too small. If it contains $2s-r$, its other elements have the sum $r$. If it contains $s+r$, they have the sum $s-r$, and the given numbers outside the subset have the sum $r$. So there are exactly twice as many subsets with the sum $2s$ as there are subsets of the given numbers with the sum $r$. This also holds if the two further numbers are equal. The new total $4s$ is even, so no doubling is needed.

We apply the reduction of Section~\ref{sec:fixed} to the new numbers, count the EFX allocations, and divide by twice the known factor in \eqref{eq:count}. The result is the number of solutions of the given instance of \#SUBSET SUM. This is a polynomial-time metric reduction, and it is not parsimonious. It works for every fixed $n\ge4$.

\paragraph{Membership in \#P.} Guess the agent who receives each chore and verify the EFX conditions. Every allocation is encoded in exactly one way. This completes the proof of Theorem~\ref{thm:count}. \qed

\section{Goods: model and results}\label{sec:goodsmodel}

\subsection{The model}

From here to Section~\ref{sec:few} the items are goods, and the letters get new meanings. There are $N$ agents and a finite set of $m$ goods. The goods are distinct objects even if their values agree. Agent $i$ has the value $v_i(S)=\sum_{g\in S}w_i(g)$ for a bundle $S$, where every $w_i(g)$ is a positive integer. We call $w_i(g)$ the \emph{value} of $g$ for agent $i$, and the list of all these numbers the \emph{row} of agent $i$. A complete allocation $A=(A_1,\dots,A_N)$ gives every good to one agent. Bundles may be empty.

\paragraph{EFX for goods.} For goods the deletion happens in the bundle of the \emph{other} agent. The allocation $A$ is \emph{EFX} if
\begin{equation}\label{eq:goodsefx}
 v_i(A_i)\ge v_i(A_j\setminus\{g\})\qquad\text{for all agents }i\ne j\text{ and all }g\in A_j .
\end{equation}
We call a bundle $A_j\setminus\{g\}$ a \emph{cut} of $A_j$. We say that agent $i$ \emph{accepts} a cut if her own bundle is worth at least as much to her. So $A$ is EFX exactly if every agent accepts every cut of every other bundle. A bundle with one good has only the empty cut, which everybody accepts. The cuts of a bundle with two goods are its single goods.

\paragraph{Egalitarian welfare.} The \emph{egalitarian welfare} of an allocation is the value of the agent who is worst off, $\min_iv_i(A_i)$. The \emph{unconstrained optimum} is the largest egalitarian welfare of all complete allocations. The \emph{constrained optimum} is the largest egalitarian welfare of all complete EFX allocations. The egalitarian price of EFX is the first number divided by the second. It is $1$ exactly if some EFX allocation attains the unconstrained optimum.

\paragraph{Favorite, floor and stock.} In all our instances one good $p$ is the unique favorite of every agent, and it has the same value $H$ for all of them:
\[
 w_i(p)=H,\qquad w_i(g)<H\quad(g\ne p).
\]
We call $H$ the \emph{floor}. An allocation \emph{meets the floor} if every agent has a bundle of value at least $H$. The \emph{stock} is the number $m$ of goods. The agents have a \emph{common strict order} if all of them rank all single goods in the same way, without ties.

The floor makes simple counting possible. The owner of $p$ needs one good to reach $H$. Every other agent needs at least two goods, since every good other than $p$ is worth less than $H$. So an allocation that meets the floor needs at least $2N-1$ goods.

\paragraph{FPTAS.} An FPTAS for the constrained optimum is an algorithm that returns, for every rational $\varepsilon\in(0,1)$, a complete EFX allocation whose egalitarian welfare is at least $(1-\varepsilon)$ times the constrained optimum, in time polynomial in the input length and $1/\varepsilon$.

\subsection{Statements}

The question is whether two goals that can be reached separately can be reached together. One goal is EFX. The other is the unconstrained egalitarian optimum.

\begin{theorem}[Attaining the egalitarian optimum under EFX with $2N$ goods]\label{thm:goods}
Consider instances with positive integer additive values and the following four properties.
\begin{enumerate}
\item There are $N$ agents and $2N$ goods.
\item All agents have the same unique favorite $p$, of the same value $H$, and they have a common strict order of all goods.
\item Two agents have identical rows, in which every good other than $p$ is worth less than $H/2$.
\item The unconstrained optimum is $H$. An allocation that attains it and a complete EFX allocation are both given with the input.
\end{enumerate}
On these instances it is strongly NP-complete to decide whether some complete EFX allocation meets the floor $H$.

In the instances of the reduction the goods other than $p$ are worth $H/3+O(N)$ to the two identical agents and $H/2+O(B'+N)$ to the others, where $B'$ is a number of the construction. For every fixed $\eta>0$ the reduction can in addition be made such that, for every single good, its largest value among the agents is at most $\frac32+\eta$ times its smallest.
\end{theorem}

\paragraph{Membership in this class can be checked.} This takes polynomial time. The only point that needs an argument is that $H$ is the optimum. Suppose that every agent receives at least $H$. Each of the two identical agents needs at least three goods if she does not hold $p$, and every other agent without $p$ needs at least two. If neither of the two held $p$, at least $1+2\cdot3+2(N-3)=2N+1$ goods would be needed. So one of them holds $p$, and the other agents need at least $3+2(N-2)=2N-1$ goods. Hence the holder of $p$ has only $p$ and receives exactly $H$. The optimum is therefore at most $H$, and the given allocation shows that it is $H$.

\paragraph{An earlier result of the author.}
A result of this kind is already in Part~V of \citet{Atashbar11}. Theorem~V.58.2 there shows that, for $N$ agents with two different additive valuations, a common strict order and $9N-6$ goods, it is strongly NP-complete to decide whether an EFX allocation gives every agent a value $\mu$, even when an allocation that gives every agent $\mu$ is supplied. In the instances of that proof $\mu$ is the optimal egalitarian value, because every allocation that gives every agent at least $\mu$ gives some agent exactly $\mu$. Theorem~\ref{thm:goods} lowers the number of goods to $2N$, in instances where the optimal value is the common value $H$ of one good that all agents like best. This makes it possible to determine the first number of goods at which the conflict occurs, and to show that, unless $\Pclass=\NP$, the bound $H/3$ on the other values in Theorem~\ref{thm:band} cannot be lowered.

Neither of the two theorems implies the other. The instances of Theorem~V.58.2 need more goods, but they have only two different rows, and the values of one good differ between the agents by a factor of at most $1+\varepsilon$.

\begin{corollary}[No FPTAS, and the price of EFX]\label{cor:goodsfptas}
Unless $\Pclass=\NP$, there is no FPTAS for the constrained optimum on the instances of Theorem~\ref{thm:goods}. On the same instances it is strongly NP-complete to decide whether the egalitarian price of EFX is $1$.
\end{corollary}

Without the restriction to $2N$ goods and to a favorite good of value $H$, the same conclusion also follows from the instances of Theorem~V.58.2 in \citet{Atashbar11}.

\begin{corollary}[The first stock with a conflict]\label{cor:stock}
Let the values be additive, and let all agents have the same unique favorite, of the same value $H$.
\begin{enumerate}
\item If $m<2N-1$, no allocation meets the floor.
\item If $m=2N-1$, every allocation that meets the floor is EFX.
\item If $m=2N$, it can happen that some allocation meets the floor and some allocation is EFX, but none is both. For every $N\ge4$ there is such an instance with the four properties of Theorem~\ref{thm:goods}.
\end{enumerate}
Hence, for every $N\ge3$, $m=2N$ is the first stock at which an allocation that meets the floor and a complete EFX allocation can both exist while no allocation has both properties. It is also the first stock at which the decision problem with both allocations given can be strongly NP-hard: at $m=2N-1$ the answer is always yes.
\end{corollary}

For $N=2$ there is no conflict at the stock $2N=4$.

For bundles of at most two goods the limit is different. If disjoint bundles of at most two goods already give every agent at least $H$, then with at most $2N$ goods an EFX allocation that meets the floor exists, and failures begin at $2N+1$ goods, for seven or more agents \citep[Chapter~78 of Part~VI, Theorem~VI.78.4]{Atashbar11}. At $2N$ goods our instances give every agent $H$ only if one agent has three goods.

Theorem~\ref{thm:goods} and these two corollaries are proved in Section~\ref{sec:goodshard}.

\begin{theorem}[A threshold at one third]\label{thm:band}
Let $m=2N$, and let all agents have a common strict order and the same unique favorite $p$, of the same value $H$, with positive additive values.
\begin{enumerate}
\item If every good other than $p$ is worth at least $H/3$ to every agent, then every given allocation that meets the floor can be changed in polynomial time into a complete EFX allocation that meets the floor.
\item For every fixed $\eta>0$, the decision problem of Theorem~\ref{thm:goods} remains strongly NP-complete, with both allocations given, if every good other than $p$ is worth at least $(\frac13-\eta)H$ to every agent.
\end{enumerate}
\end{theorem}

Section~\ref{sec:band} has the proof. In part~1 the given allocation is needed. This part does not decide whether the floor can be met. By part~2, unless $\Pclass=\NP$, the constant $1/3$ in part~1 cannot be replaced by a smaller constant.

\paragraph{The smallest stock.} At the stock $2N-1$ the conflict disappears, but the floor itself is hard to meet. In the next statement the values may also be top-two. A \emph{top-two} value counts only the two most valuable goods of a bundle: the value of a bundle with two or more goods is the sum of its two largest single values. A bundle with fewer goods has the sum of all its values.

\begin{theorem}[The floor itself at the smallest stock]\label{thm:minstock}
Fix a rational $\eta\in(0,\frac14]$. Consider instances with $N$ agents, $2N-1$ goods, a common strict order, positive integer values of the single goods, and a common unique favorite $p$ of the same value $H$, in which
\begin{equation}\label{eq:halfband}
 (1-\eta)\tfrac H2<w_i(g)<(1+\eta)\tfrac H2\qquad(g\ne p).
\end{equation}
The values of bundles may be additive or top-two. In both cases each of the following questions is strongly NP-complete.
\begin{enumerate}
\item Does some complete EFX allocation meet the floor?
\item Does some complete allocation meet the floor?
\item Can the agents be given disjoint bundles of at most two goods each, possibly leaving goods over, so that every agent reaches $H$?
\end{enumerate}
Every instance of the reduction has a complete EFX allocation, which can be written down directly. Unless $\Pclass=\NP$, there is no FPTAS for the constrained optimum on these instances.
\end{theorem}

\begin{corollary}[Top-two values]\label{cor:toptwo}
Let the values be top-two, with a common unique favorite $p$ of the same value $H$, and let $m\le2N$. Given any complete allocation that meets the floor, a complete EFX allocation that meets the floor can be found in polynomial time.
\end{corollary}

Theorem~\ref{thm:minstock} and Corollary~\ref{cor:toptwo} are proved in Section~\ref{sec:minstock}. They show where the difficulty lies. With $2N-1$ goods it lies in the floor, and nothing is promised about the floor. With $2N$ goods and additive values the problem stays hard even if an allocation that meets the floor and an EFX allocation are both given. For top-two values the first of these two allocations is already enough.

For at most $2N$ goods Corollary~\ref{cor:toptwo} is contained in Fact~2 of Chapter~78, Part~VI of \citet{Atashbar11}. The bound $2N$ cannot be raised in general: for every $N\ge7$ there are top-two agents and $2N+1$ goods for which the floors can be met but not together with EFX (Theorem~VI.78.2 there).

\begin{theorem}[Counting for goods]\label{thm:goodscount}
On the instances of Theorem~\ref{thm:goods}, counting the complete allocations that are EFX and meet the floor is strongly \#P-complete under polynomial-time metric reductions. Agents are labeled, and goods of equal value count as different objects.
\end{theorem}

Here \emph{strongly} means that the hardness holds when all values are bounded by a polynomial in the number of agents and goods. Section~\ref{sec:goodscount} has the proof.

The last result for goods says when the problem becomes easier. It uses the class RP. A decision problem is in RP if it has a randomized polynomial-time algorithm that never answers yes on a no-instance and that answers yes with probability at least $\frac12$ on every yes-instance.

\begin{theorem}[Few different rows]\label{thm:few}
Let the values be additive, positive and rational, with a common unique favorite $p$ of the same value $H$. Let $m=2N-1+t$ with a fixed integer $t\ge0$.
\begin{enumerate}
\item If the number of different rows is a fixed number $d$, then deciding whether some complete EFX allocation meets the floor is in RP. If there is such an allocation, one can be found with any prescribed failure probability $\delta>0$, in time polynomial in the input length and in $\log(1/\delta)$.
\item If all agents except at most a fixed number $k$ of them have one and the same row, then both the decision and the search have deterministic polynomial-time algorithms.
\end{enumerate}
No allocation has to be given with the input.
\end{theorem}

Section~\ref{sec:few} has the proof. Here the excess $t$ is counted from $2N-1$ and not from $N$. So $m-N$ may grow with the number of agents.

\section{Goods: hardness with twice as many goods as agents}\label{sec:goodshard}

This section proves Theorem~\ref{thm:goods} and its two corollaries.

\subsection{Road map}

We reduce from Numerical Three-Dimensional Matching. The input consists of three lists of positive integers,
\[
 X=(x_1,\dots,x_n),\qquad Y=(y_1,\dots,y_n),\qquad Z=(z_1,\dots,z_n),
\]
and a target $B$. The question is whether the numbers can be grouped into $n$ triples, each with one number from every list and with the sum $B$. In other words: are there permutations $\pi,\sigma$ of $\{1,\dots,n\}$ with
\[
 x_{\pi(i)}+y_{\sigma(i)}+z_i=B\qquad\text{for every }i\,?
\]
This problem is strongly NP-complete: it stays NP-complete if all numbers are bounded by a polynomial in $n$. See Garey and Johnson (\citeyear{GJ}, problem SP16); see also \citet[Section~2, Theorem~2.4]{PathPuzzles}, where a proof is given.

The instance that we build has the following agents and goods.
\begin{itemize}
\item \emph{Agents:} one \emph{regular} agent for every number $z_i$, and two identical \emph{guards}.
\item \emph{Goods:} one good $X_j$ for every $x_j$, one good $Y_j$ for every $y_j$, three \emph{trigger} goods $g_1,g_2,g_3$, and the favorite $p$.
\end{itemize}
If the floor is met, one guard has $p$ alone, the other guard has the three triggers, and every regular agent has two goods. Now EFX comes in. The regular agents look at the three triggers. They accept this bundle, with one trigger deleted, only if their own pair reaches a second and higher number $T$. A pair reaches $T$ exactly if it has one $X$ and one $Y$ whose source numbers, together with $z_i$, have a sum of at least $B$. Since the sum of all numbers is $nB$, every sum must then be exactly $B$. The steps are:
\begin{enumerate}
\item the construction, and the facts about it that we use (Sections~\ref{sec:goodscon} and~\ref{sec:goodsfacts});
\item an allocation that meets the floor, for every source instance (Section~\ref{sec:firstgiven});
\item the form of all allocations that meet the floor (Section~\ref{sec:form});
\item EFX on top of this form is the same as a numerical matching (Section~\ref{sec:encode});
\item an EFX allocation, for every source instance (Section~\ref{sec:secondgiven}).
\end{enumerate}

\subsection{Construction}\label{sec:goodscon}

\paragraph{The source.} An instance with $n=1$ is decided directly and replaced by a fixed instance with the same answer. If some entry is at least $B$, or the total sum is not $nB$, the answer is no. The fixed instances are
\begin{align*}
 &X=(1,1),\quad Y=(1,2),\quad Z=(1,2),\quad B=4\qquad\text{(yes)},\\
 &X=Z=(1,1),\quad Y=(1,3),\quad B=4\qquad\text{(no)}.
\end{align*}
From now on $n\ge2$, all entries are strictly below $B$, and the total sum is $nB$.

\paragraph{Parameters.} Let
\begin{gather*}
 \lambda=4n+2,\qquad B'=\lambda B,\\
 D=100\bigl(B'+(2n+4)^2+1\bigr),\qquad C=D+3B'+4n,\\
 H=3(C+D),\qquad T=3(C+D+B')=H+3B' .
\end{gather*}
The numbers $H$ and $T$ are even, and $H$ is divisible by three. The factor $\lambda$ stretches the source numbers, so that small additions cannot change a comparison of sums. The large number $D$ makes all other terms small in comparison with $H$. For a fixed $\eta>0$ the factor $100$ is replaced by $\max\{100,\lceil8/\eta\rceil\}$. Every inequality below that involves $D$ is a lower bound on $D$, so it continues to hold.

\paragraph{Ranks.} Order the numbers $x_1,\dots,x_n$ by size, and equal numbers by their index. Let $\rho^X_j\in\{1,\dots,n\}$ be the rank of $x_j$ in this order, with rank $1$ for the smallest. Define $\rho^Y_j$ in the same way from $y_1,\dots,y_n$. The ranks are small additions to the values. They make the order of the goods strict.

\paragraph{Agents, goods and values.} There are $N=n+2$ agents, the $n$ regular agents and the two guards, and $2n+3+1=2N$ goods: $X_1,\dots,X_n$, $Y_1,\dots,Y_n$, $g_1,g_2,g_3$ and $p$. Table~\ref{tab:goods} gives the values.

\begin{table}[ht]
\centering
\caption{Values of single goods in the reduction from Numerical Three-Dimensional Matching. The goods are listed in the common order, from the least to the most valuable.}\label{tab:goods}
\begin{tabular}{lcc}
\toprule
good & regular agent $i$ & each of the two guards\\
\midrule
$Y_j$ & $3\,(D+\lambda y_j+\rho^Y_j)$ & $H/3-3n-3+\rho^Y_j$\\
$g_1$ & $T/2-2$ & $H/3-1$\\
$g_2$ & $T/2-1$ & $H/3$\\
$g_3$ & $T/2+1$ & $H/3+1$\\
$X_j$ & $3\,(C+\lambda(x_j+z_i)+\rho^X_j)$ & $H/3+1+\rho^X_j$\\
$p$ & $H$ & $H$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{What we use about the values}\label{sec:goodsfacts}

\paragraph{Common order and size.} All values are positive integers. For a regular agent every $Y$ is worth less than $g_1$, every $X$ is worth more than $g_3$, and every $X$ is worth less than $H$. For a guard the same holds. Among the goods $X$, and among the goods $Y$, the ranks break ties in the same way for everybody, and they do not reverse a strict comparison. So all agents have the common strict order
\[
 \text{the goods }Y,\quad g_1,\ g_2,\ g_3,\quad\text{the goods }X,\quad p ,
\]
and $p$ is the unique favorite. For a guard, the values of the goods other than $p$ lie between $H/3-3n-2$ and $H/3+n+1$. This is less than $H/2$. For a regular agent these values are $H/2+O(B'+n)$, with a constant that does not depend on $D$.

\paragraph{The ratio of the values of one good.} The largest value of a good other than $p$ for a regular agent is at most $3D+15B'+15n$, and the smallest value for a guard is at least $2D+3B'+n-2$. With the factor $\max\{100,\lceil8/\eta\rceil\}$ in $D$ we have $2\eta D\ge16(B'+n)$. So the ratio is at most $\frac32+\eta$, which is the last sentence of Theorem~\ref{thm:goods}. All values are polynomially bounded if the source numbers are.

\paragraph{Pairs of a regular agent.} Let a regular agent $i$ have the pair $X_j,Y_\ell$. Its value is
\[
 H+3\bigl(\lambda(x_j+y_\ell+z_i)+\rho^X_j+\rho^Y_\ell\bigr).
\]
The two ranks add at most $2n$, and $2n<\lambda$. This gives two facts:
\begin{align}
 w_i(X_j)+w_i(Y_\ell)&>H, \label{eq:XYH}\\
 w_i(X_j)+w_i(Y_\ell)\ge T
 &\iff x_j+y_\ell+z_i\ge B. \label{eq:XYT}
\end{align}
Two goods $Y$ are worth less than $H$ to her. A trigger and a $Y$ are also worth less than $H$, since even the best of these pairs has at most the value
\[
 (3D+6B'+6n+1)+(3D+3B'+3n)=H-3n+1<H .
\]
Two triggers are worth at most $w_i(g_2)+w_i(g_3)=T$.

\subsection{A worked example}\label{sec:goodsexample}

Let $n=2$, $X=(1,1)$, $Y=(1,2)$, $Z=(1,2)$ and $B=4$. A solution is $1+2+1=4$ and $1+1+2=4$. The parameters are
\[
 \lambda=10,\quad B'=40,\quad D=10\,500,\quad C=10\,628,\quad H=63\,384,\quad T=63\,504 .
\]
There are four agents and eight goods. Table~\ref{tab:goodsex} gives their values.

\begin{table}[ht]
\centering
\caption{The values in the example with four agents and eight goods.}\label{tab:goodsex}
\begin{tabular}{lrrrrrrrr}
\toprule
& $Y_1$ & $Y_2$ & $g_1$ & $g_2$ & $g_3$ & $X_1$ & $X_2$ & $p$\\
\midrule
regular agent 1 & 31\,533 & 31\,566 & 31\,750 & 31\,751 & 31\,753 & 31\,947 & 31\,950 & 63\,384\\
regular agent 2 & 31\,533 & 31\,566 & 31\,750 & 31\,751 & 31\,753 & 31\,977 & 31\,980 & 63\,384\\
each guard & 21\,120 & 21\,121 & 21\,127 & 21\,128 & 21\,129 & 21\,130 & 21\,131 & 63\,384\\
\bottomrule
\end{tabular}
\end{table}

The three triggers are worth exactly $63\,384=H$ to a guard. The two best of them are worth exactly $63\,504=T$ to a regular agent. Agent~1 with $X_1$ and $Y_2$ has $63\,513$, which is at least $T$: the source numbers $1$, $2$ and $z_1=1$ have the sum $4=B$. With $X_1$ and $Y_1$ she has $63\,480$. This still meets the floor, but it is less than $T$: the source numbers have the sum $3$. Then she does not accept the triggers $g_2,g_3$, and the allocation is not EFX. This is the difference that encodes the matching.

\subsection{An allocation that meets the floor}\label{sec:firstgiven}

Give $p$ to one guard, the three triggers to the other guard, and to every regular agent one $X$ and one $Y$, in any way. The first guard has $H$. The second has
\[
 (H/3-1)+H/3+(H/3+1)=H .
\]
Every regular agent has more than $H$ by~\eqref{eq:XYH}. So the floor is met. This allocation is written down without knowing whether the source has a solution. It is the first of the two allocations that are given with the instance.

\subsection{The form of every allocation that meets the floor}\label{sec:form}

Let an allocation be given in which every agent has at least $H$.

\paragraph{One guard has $p$ and nothing else.} A guard without $p$ needs at least three goods, because every good other than $p$ is worth less than $H/2$ to her. A regular agent without $p$ needs at least two goods. Suppose that a regular agent had $p$. Then at least
\[
 1+2(n-1)+2\cdot3=2n+5
\]
goods would be needed, and there are only $2n+4$. So a guard has $p$. The other guard has at least three goods, and the $n$ regular agents have at least two each. With $p$ this makes $2n+4$ goods, which is the whole stock. So the numbers are exact: the first guard has only $p$, the second has exactly three goods, and every regular agent has exactly two.

\paragraph{The other guard has no $Y$.} A good $Y$ together with the two most valuable goods other than $p$ is worth to her at most
\[
 (H/3-2n-3)+2(H/3+n+1)=H-1 .
\]

\paragraph{The other guard has the three triggers.} Suppose that she has $k\ge1$ goods $X$, and so $3-k$ triggers. Then $k$ triggers and $n-k$ goods $X$ are left for the $n$ regular agents. So at least $k$ of these agents have no $X$. We saw that two goods $Y$, or a trigger and a $Y$, do not reach $H$. So every regular agent without an $X$ has two triggers. This needs at least $2k$ triggers, and only $k$ are left. This is a contradiction. So the second guard has $g_1,g_2,g_3$.

\paragraph{The unconstrained optimum is $H$.} In every allocation that meets the floor, the guard with $p$ has exactly $H$. So no allocation has an egalitarian welfare above $H$. By Section~\ref{sec:firstgiven} the value $H$ is attained.

\subsection{EFX on top of the floor is a numerical matching}\label{sec:encode}

\paragraph{From an allocation to a matching.} Let an EFX allocation meet the floor. By Section~\ref{sec:form} one guard has the three triggers. Every regular agent accepts the cut $\{g_2,g_3\}$, which is worth $T$ to her. So every regular pair is worth at least $T$. The triggers and $p$ are with the guards, so the regular agents share the goods $X$ and $Y$. None of them has two goods $Y$, since such a pair is worth less than $H$. There are $n$ goods $X$ and $n$ pairs, so every pair has one $X$ and one $Y$. By~\eqref{eq:XYT} each pair, together with the number $z_i$ of its owner, gives three source numbers with a sum of at least $B$. All these sums together are $nB$. So each of them is exactly $B$, and we have a numerical matching.

\paragraph{From a matching to an allocation.} Let a numerical matching be given. Take the allocation of Section~\ref{sec:firstgiven} in which every regular agent has the pair that the matching gives to her number $z_i$. By~\eqref{eq:XYT} every regular pair is worth at least $T$. We check all cuts.
\begin{itemize}
\item \emph{The cuts of the three triggers.} They are worth at most $T$ to a regular agent, and at most $2H/3+1<H$ to the guard with $p$. So they are accepted.
\item \emph{All other cuts.} The other bundles have one or two goods. Their cuts are empty or single goods, and a single good is worth at most $H$ to everybody.
\end{itemize}
So the allocation is EFX, and it meets the floor.

\subsection{An EFX allocation for every source instance}\label{sec:secondgiven}

Let $Y_{(1)}$ and $Y_{(2)}$ be the two least valuable goods $Y$ in the common order, with $Y_{(1)}$ below $Y_{(2)}$. Give
\begin{itemize}
\item $p$ to one guard, and $g_2,g_3$ to the other guard;
\item $g_1,Y_{(1)},Y_{(2)}$ to the first regular agent;
\item two goods $X$ to the second regular agent;
\item one of the remaining goods $X$ and one of the remaining goods $Y$ to each further regular agent. For $n=2$ there is no further agent.
\end{itemize}
This uses every good. We check that it is EFX, whether or not the source has a solution.

\paragraph{Regular agents.} Each of them has at least $H$. For a pair of one $X$ and one $Y$ this is \eqref{eq:XYH}. For two goods $X$ it holds because each is worth more than $H/2$. For the first regular agent it holds because her three goods are worth more than $9D$, while $H=6D+9B'+12n$. Cuts that are single goods are worth less than $H$ to all of them, so these are accepted.

The only cuts with two goods come from the bundle of the first regular agent, and the other agents must accept them. The best of these cuts for a regular agent is $g_1$ with $Y_{(2)}$. A pair of one $X$ and one $Y$ is worth more to her: the $X$ is worth more than $g_1$, and the $Y$ is worth at least as much as $Y_{(2)}$. Two goods $X$ are also worth more.

\paragraph{The guards.} The guard with $g_2,g_3$ has $2H/3+1$. Apart from $p$, which is alone in its bundle, this is more than any single good. It is also more than every cut of the bundle of the first regular agent: the trigger $g_1$ and a $Y$ are worth at most $2H/3-2n-4$ to her, and two goods $Y$ are worth less. The guard with $p$ has $H$ and accepts all these cuts too.

So the allocation is EFX. It is the second of the two allocations that are given with the instance.

That an EFX allocation exists is no surprise: for additive agents who rank the goods in the same order it always exists and is found in polynomial time \citep[Theorem~B.1]{PR}. We print one for the sake of a direct check.

\subsection{Proofs of the theorem and its corollaries}

\begin{proof}[Proof of Theorem~\ref{thm:goods}]
By Section~\ref{sec:encode} the constructed instance has an EFX allocation that meets the floor if and only if the source has a numerical matching. Sections~\ref{sec:firstgiven}, \ref{sec:form} and~\ref{sec:secondgiven} show that the instance has the four properties and that both given allocations can be computed in polynomial time. All values are polynomially bounded if the source numbers are. As shown after the theorem, membership in the class can be checked in polynomial time. The problem is in NP: for a given allocation we compute all sums and test the floor and the inequalities~\eqref{eq:goodsefx}. The two additional statements were shown in Section~\ref{sec:goodsfacts}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:goodsfptas}]
The given EFX allocation shows that there is something to maximize over. All values are integers. So the constrained optimum is $H$ if the answer is yes, and at most $H-1$ if it is no. Suppose there is an FPTAS and run it with $\varepsilon=1/(2H)$. This takes polynomial time, because $H$ is polynomially bounded when the source numbers are written in unary. If the answer is yes, the returned allocation has an egalitarian welfare of at least
\[
 \Bigl(1-\frac1{2H}\Bigr)H=H-\frac12>H-1 ,
\]
hence of $H$. If the answer is no, it has at most $H-1$. So the FPTAS would decide the problem of Theorem~\ref{thm:goods}. The statement on the price of EFX follows because the unconstrained optimum is $H$.
\end{proof}

The corollary does not exclude a PTAS, and it says nothing against the existence of EFX allocations.

\begin{proof}[Proof of Corollary~\ref{cor:stock}]
The owner of $p$ needs at least one good and every other agent at least two. This proves part~1. If $m=2N-1$ and the floor is met, these numbers are exact: one bundle is $p$ alone and all others are pairs. Every cut is empty or a single good, which is worth at most $H$ to everybody. So everybody accepts it. This proves part~2.

For part~3 let $N\ge4$ and $n=N-2\ge2$. The source
\[
 X=Z=(1,\dots,1),\qquad Y=(1,3,2,\dots,2),\qquad B=4
\]
has the sum $4n=nB$. It has no solution, since the number $1$ in $Y$ only gives the sum $3$. The instance that we build from it has an allocation that meets the floor and an EFX allocation, but none that is both.

For $N=3$ the example below applies. By part~2 the answer at the stock $2N-1$ is always yes if an allocation that meets the floor is given. This proves the last two sentences.
\end{proof}

\paragraph{Three agents and six goods.} The conflict occurs already for $N=3$. Take the values of Table~\ref{tab:goods} for $n=1$, $x_1=y_1=z_1=1$ and $B=4$. These numbers do not have the sum $nB$. So this is not an instance of the reduction, and we argue directly. The allocation of Section~\ref{sec:firstgiven} still meets the floor. The counting of Section~\ref{sec:form} still shows that one guard has the three triggers if the floor is met. The only regular agent then has $X_1$ and $Y_1$. By~\eqref{eq:XYT} this pair is worth less than $T$, since $1+1+1<4$. So no EFX allocation meets the floor.

An EFX allocation exists here too: one guard has $p$, the other has $g_2,g_3$, and the regular agent has $X_1,Y_1,g_1$. For the second guard the best cut of this last bundle is $X_1,g_1$. It is worth
\[
 (H/3+2)+(H/3-1)=2H/3+1 ,
\]
which is exactly the value of her own bundle. All other cuts are worth less to her, and the other two agents accept all cuts.

\paragraph{Two agents and four goods.} For $N=2$ there is no conflict. Let an allocation meet the floor and not be EFX. Then the owner of $p$ has only $p$, and she does not accept some cut of the other agent's three goods. If every cut of these three goods is worth at most $H$ to the other agent, the two exchange their bundles. Otherwise the other agent values some two of the three goods above $H$. Give her these two goods, and give the first agent $p$ with the remaining good. In both cases the new allocation is EFX and meets the floor.

\section{Goods: the threshold at one third}\label{sec:band}

The proof of part~1 is a construction. The bundle with three goods is the only one that can cause envy, so we make it as unattractive as possible. If this is not enough, one exchange of bundles or a new pairing of the goods is.

\begin{proof}[Proof of Theorem~\ref{thm:band}, part~1]
Let an allocation that meets the floor be given. The owner of $p$ has at least one good, all other agents have at least two, and there are $2N$ goods. So one good is in excess, and there are two cases.

\paragraph{The owner of $p$ has two goods.} Then all bundles are pairs. Every cut is a single good, which is worth at most $H$. So the allocation is EFX.

\paragraph{The owner of $p$ has only $p$.} Then one other bundle is a triple, and all remaining bundles are pairs. We proceed in three steps.

\emph{Step 1: the triple gets the three least valuable goods.} Let $h_1,h_2,h_3$ be the three least valuable goods in the common order, from the least valuable upward. Whenever one of them is in a pair, exchange it with a good of the triple that is not one of them. The owner of the pair does not lose. In the end the triple is $\{h_1,h_2,h_3\}$. It is worth at least $3\cdot H/3=H$ to every agent, so the floor is still met. Both goods of every pair now rank above $h_3$. So every owner of a pair accepts all cuts of the triple. All cuts of pairs are single goods and are accepted by everybody. Only one comparison can still fail: the owner of $p$ has $H$, and she may not accept the best cut $\{h_2,h_3\}$ of the triple.

\emph{Step 2: if some agent values this cut at most at $H$.} If the owner of $p$ does, the allocation is EFX. Otherwise let another agent $j$ do so, and let $i$ be the owner of $p$. Agents $i$ and $j$ exchange their bundles.
\begin{itemize}
\item Agent $j$ now has $p$ and the value $H$. She was chosen so that she accepts the largest cut of the triple, whoever now holds the triple. She also accepts all single goods.
\item If agent $j$ had a pair, agent $i$ now has this pair. Both of its goods rank above $h_3$. So it is worth more to her than $\{h_2,h_3\}$, which she values above $H$. She accepts the cuts of the triple and the single goods.
\item If agent $j$ had the triple, agent $i$ now has it. It is worth at least $H$ to her, so she accepts all single goods.
\item All other agents keep their bundles. They accept all cuts as before.
\end{itemize}
So the new allocation is EFX and meets the floor.

\emph{Step 3: if every agent values this cut above $H$.} Give $h_1$ to the owner of $p$, and divide the other goods into pairs in any way, one for each other agent. Each of these pairs is worth at least as much as $\{h_2,h_3\}$ to everybody, hence more than $H$. All bundles are pairs, and the floor is met. So the allocation is EFX.

The construction sorts the goods and makes a bounded number of exchanges. Its proof uses only that the three least valuable goods are together worth at least $H$ to every agent.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:band}, part~2]
Take the instances of Section~\ref{sec:goodscon}. For a guard every good other than $p$ is worth at least $H/3-3n-2$. For a regular agent these values are $H/2+O(B'+n)$, with a constant that does not depend on $D$. All of these are above $H/3$. Use the factor $\max\{100,\lceil8/\eta\rceil\}$ in $D$. Then
\[
 \eta H\ge6\eta D\ge48(2n+4)^2>3n+2 ,
\]
so the values of the guards are at least $(\frac13-\eta)H$. All inequalities of Section~\ref{sec:goodshard} stay valid, and the values stay polynomially bounded.
\end{proof}

\section{Goods: the floor at the smallest stock}\label{sec:minstock}

\subsection{Road map}

We prove Theorem~\ref{thm:minstock} by a second and simpler reduction from Numerical Three-Dimensional Matching. There is one \emph{regular} agent for every number $z_i$ and one \emph{dummy} agent. There are $2n+1$ goods: one for every $x_j$, one for every $y_j$, and $p$. If the floor is met, the dummy agent has $p$. Each regular agent then has one $X$ and one $Y$, and this pair meets the floor exactly if the three source numbers have a sum of at least $B$. So here the floor itself encodes the matching, and EFX holds without further conditions.

The reduction is close to that of Theorem~II.12.1 in \citet{Atashbar11}, where every agent must receive exactly two goods. Here this number is not prescribed; it follows from the floor.

\subsection{Construction}

As in Section~\ref{sec:goodscon} we assume that all source numbers are smaller than $B$ and that their sum is $nB$. If one of these conditions fails, there is no solution, and we use the fixed instance with the answer no that is given there. The ranks $\rho^X_j$ and $\rho^Y_j$ are those of Section~\ref{sec:goodscon}. The numbers $\lambda$ and $B'$ are the same, and $D$, $C$ and $H$ have new values in this section:
\begin{gather*}
 \lambda=4n+2,\qquad B'=\lambda B,\qquad D=\Bigl\lceil\Bigl(10+\frac4\eta\Bigr)(B'+n+1)\Bigr\rceil,\\
 C=D+3B'+4n,\qquad H=C+D+B' .
\end{gather*}
There are $N=n+1$ agents and $2N-1=2n+1$ goods. Everybody values $p$ at $H$. The regular agent $i$ has the values
\[
 w_i(X_j)=C+\lambda(x_j+z_i)+\rho^X_j,\qquad w_i(Y_j)=D+\lambda y_j+\rho^Y_j .
\]
The dummy agent has the values
\[
 \frac H2-(n-\rho^X_j+1)\ \text{ for }X_j,\qquad \frac H2-(2n-\rho^Y_j+1)\ \text{ for }Y_j .
\]
They are integers, because $H=2D+4B'+4n$ is even.

\paragraph{Order and size.} Everybody ranks the goods $Y$ by $\rho^Y$, then the goods $X$ by $\rho^X$, then $p$. For regular agents this holds because $C-D=3B'+4n$ and the source numbers are smaller than $B$. We have $H/2=D+2B'+2n$. So the distance of a value from $H/2$ is at most
\[
 3B'+3n\ \text{ for }X_j,\qquad 2B'+2n\ \text{ for }Y_j,\qquad 2n\ \text{ for the dummy agent}.
\]
By the choice of $D$ all three numbers are smaller than $\eta H/2$. This gives \eqref{eq:halfband}. In particular every good other than $p$ has a positive value below $H$. For a fixed $\eta$ all values are polynomial in $n$ and $B$.

\paragraph{Pairs of a regular agent.} Two goods $Y$ are worth at most $2D+2B'+2n<H$ to her. The goods $X_j$ and $Y_\ell$ are worth
\[
 C+D+\lambda(x_j+y_\ell+z_i)+\rho^X_j+\rho^Y_\ell .
\]
The ranks add more than $0$ and at most $2n$, and $2n<\lambda$. So this pair meets the floor if and only if $x_j+y_\ell+z_i\ge B$.

\subsection{Proofs}

\begin{proof}[Proof of Theorem~\ref{thm:minstock}]
\emph{From the floor to a matching.} Let a complete allocation meet the floor. We do not assume that it is EFX.

First, the dummy agent has $p$. With top-two values this holds because any two other goods are worth less than $H$ to her. With additive values she would need at least three goods without $p$. The owner of $p$ needs at least one good and the other $n-1$ regular agents at least two each. This makes
\[
 3+1+2(n-1)=2n+2
\]
goods, one more than there are.

Every regular agent now needs at least two goods. So the dummy agent has only $p$, and every regular agent has exactly two goods. None of these pairs consists of two goods $Y$. There are $n$ goods $X$ and $n$ pairs, so each pair has one $X$ and one $Y$. Each pair meets the floor, so each of the $n$ sums of source numbers is at least $B$. Their total is $nB$. So each is exactly $B$, and we have a numerical matching.

\emph{From a matching to the floor.} Give $p$ to the dummy agent, and to every regular agent the pair of the matching. Everybody meets the floor. Every cut is empty or a single good of value below $H$. So the allocation is EFX, with additive and with top-two values. This proves the equivalence for questions~1 and~2.

\emph{Question 3.} Let the agents have disjoint bundles of at most two goods, and let every agent reach $H$. The dummy agent has $p$, since two other goods are not enough for her, and every regular agent has exactly two goods. This uses all $2n+1$ goods. So question~3 has the same answer as question~2 on these instances.

\emph{Membership in NP.} An allocation, or the list of disjoint bundles, is checked in polynomial time.

\emph{An EFX allocation for every source instance.} Give $p$ to the dummy agent, and to every regular agent one $X$ and one $Y$, in any way. Every regular agent has more than $(1-\eta)H$, and every cut is worth less than $(1+\eta)H/2$ to everybody. Since $\eta\le\frac14$, we have $1-\eta>(1+\eta)/2$. So the allocation is EFX.

\emph{No FPTAS.} If the answer is yes, the constrained optimum is $H$, because the dummy agent has exactly $p$ whenever the floor is met. If the answer is no, it is at most $H-1$, because all values are integers. As in the proof of Corollary~\ref{cor:goodsfptas}, an FPTAS with $\varepsilon=1/(2H)$ would tell the two cases apart in polynomial time.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:toptwo}]
The owner of $p$ keeps only $p$. Every other agent keeps the two most valuable goods of her bundle. With top-two values her value does not change, so she still has at least $H$. She has two goods, since one good other than $p$ is worth less than $H$. So $2N-1$ goods are kept, and at most one good is left. If there is one, the owner of $p$ gets it. Now every bundle has at most two goods, and every agent has at least $H$. Every cut is empty or a single good of value at most $H$. So the allocation is EFX.
\end{proof}

\section{Goods: counting}\label{sec:goodscount}

This section proves Theorem~\ref{thm:goodscount}.

\subsection{Road map}

We reduce from the problem of counting the perfect matchings of a bipartite graph, which is the permanent of a matrix with entries $0$ and $1$. As said in Section~\ref{sec:model}, this problem is \#P-complete under metric reductions. Metric reductions can be composed, so a metric reduction from this problem is enough. First we turn the graph into an instance of Numerical Three-Dimensional Matching and count its solutions. Then we apply the reduction of Section~\ref{sec:goodshard} and count the allocations. In both steps the count is multiplied by a known number.

\subsection{From a graph to three lists of numbers}\label{sec:graphlists}

Let the graph have $s$ vertices on each side, numbered $1,\dots,s$, and $M$ edges. If some vertex has no edge, or if $M\le1$, the number of perfect matchings is found directly. So let every vertex have an edge, and let $M\ge2$. The degree $\deg(v)$ is the number of edges at the vertex $v$.

Every source number is written with three digits. The first two digits say which vertices are meant. The third digit is a \emph{flag}.
\begin{itemize}
\item \emph{List $Z$:} for every edge $(a,b)$ one \emph{marker} with the digits $(s-a,\,s-b,\,1)$.
\item \emph{List $X$:} for every left vertex $a$ one \emph{real token} with the digits $(a,0,3)$, and $\deg(a)-1$ \emph{spare tokens} with the digits $(a,0,2)$.
\item \emph{List $Y$:} for every right vertex $b$ one real token with the digits $(0,b,1)$, and $\deg(b)-1$ spare tokens with the digits $(0,b,2)$.
\end{itemize}
Each list has $M$ entries. Tokens are distinct objects even if their digits agree. The digits $(u_0,u_1,u_2)$ stand for the number $u_0+u_1R+u_2R^2$, and the target $B$ has the digits $(s,s,5)$:
\[
 R=1+M\max(s,5),\qquad B=s+sR+5R^2 .
\]
The sum of one digit over all entries of the three lists is smaller than $R$. So no carry occurs in any sum that we use. Every number is positive and smaller than $B$.

\paragraph{The total is $MB$.} For the first two digits this follows by counting the edges at each vertex. The flags have the total $5M$: markers give $M$, left tokens $2M+s$, and right tokens $2M-s$.

\paragraph{The solutions.} A triple with the sum $B$ consists of the marker of an edge $(a,b)$, a left token and a right token. The first two digits force the tokens to belong to $a$ and to $b$. The flags of the triple then have the following sum:
\begin{center}
\begin{tabular}{lcccc}
\toprule
left token, right token & real, real & spare, spare & real, spare & spare, real\\
\midrule
sum of the three flags & $5$ & $5$ & $6$ & $4$\\
\bottomrule
\end{tabular}
\end{center}
So either both tokens are real or both are spare. Each vertex has one real token. So the edges with two real tokens form a perfect matching of the graph. Conversely, let a perfect matching be given. Its edges receive the real tokens. At every vertex $v$ the $\deg(v)-1$ spare tokens go to the other $\deg(v)-1$ edges, in any order. So each perfect matching comes from exactly
\[
 \Phi=\prod_v(\deg(v)-1)!
\]
solutions, where the product is over all vertices of both sides. Here we count the ways to give the tokens to the labeled markers. There is no further factor $M!$.

\subsection{From the lists to allocations}

\begin{proof}[Proof of Theorem~\ref{thm:goodscount}]
Apply the reduction of Section~\ref{sec:goodshard} with $n=M$ to these lists. By Sections~\ref{sec:form} and~\ref{sec:encode}, an allocation that is EFX and meets the floor consists of a numerical matching and of the choice of the guard who has $p$. Conversely, every numerical matching with either choice gives one such allocation. If the graph has $K$ perfect matchings, the number of these allocations is therefore exactly
\[
 2\,\Phi\,K .
\]
We divide the count by the known number $2\Phi$ and obtain $K$. This is a polynomial-time metric reduction, and it is not parsimonious. All numbers are polynomially bounded in the size of the graph, and both allocations that belong to the instance can be written down.

The problem is in \#P: an allocation is encoded in exactly one way by the list of the owners of the goods, and we check in polynomial time that it is EFX and that every agent has at least $H$.
\end{proof}

This count differs from the count of all EFX allocations of goods, which \citet{NeohTeh} treat. There no floor is imposed.

\section{Goods: few different rows}\label{sec:few}

This section proves Theorem~\ref{thm:few}.

\subsection{Road map}

If the floor is met and there are only $2N-1+t$ goods, almost all bundles are pairs. We try all possibilities for the few exceptional bundles. What remains is to give a pair to every other agent. This is a matching problem: the goods are the vertices, and a pair that is good enough for a row is an edge in the color of this row. We need a perfect matching with a prescribed number of edges of every color. For two colors this is the \emph{Exact Matching} problem, which is in RP by a result of Mulmuley, Vazirani and Vazirani. We use their algebraic method \citep[Theorem~4]{MVV}, with one variable for each of the fixed number of colors; see \citet{ElMaalouly} for an overview of this problem. We give the argument for several colors in full.

\paragraph{Relation to earlier algorithms.} As in the proof of Theorem~6.2 of \citet{LimNeohTeh}, we list the few large bundles and complete the allocation by a matching. There all other agents receive one good; here they receive two, so a matching with prescribed colors is needed. For bundles of exactly two goods this method and the pairing of the smallest with the largest good are in Part~II, Chapter~12 of \citet{Atashbar11} and its supplement. The theorem here adds the floor $H$ and a fixed number of further goods.

\subsection{The exceptional bundles}\label{sec:except}

In an allocation that meets the floor, the owner of $p$ has at least one good and every other agent at least two. These numbers have the sum $2N-1$. So exactly $t$ goods are in excess of them. We go through all possibilities for
\begin{itemize}
\item the owner of $p$ and her whole bundle;
\item all other agents with three or more goods, and their whole bundles.
\end{itemize}
There are at most $t$ agents of the second kind. All these bundles together have at most $1+2t+t=1+3t$ goods. So for fixed $t$ the number of possibilities is polynomial. We keep only those in which the bundles are disjoint, the owners are distinct, and the excess is exactly $t$. Then two goods are left for each remaining agent. We discard a possibility if one of these owners does not meet the floor or does not accept a cut of another of these bundles. In a possibility that we keep, we call the bundles the \emph{fixed} bundles.

\paragraph{When a pair is good enough.} For a row $h$ let
\[
 \theta_h=\max\bigl\{H,\ v_h(S\setminus\{g\}):\ S\text{ a fixed bundle},\ g\in S\bigr\}.
\]
A remaining agent with the row $h$ can take a pair exactly if the pair is worth at least $\theta_h$ to her. Indeed, $\theta_h$ contains the floor and all cuts of the fixed bundles. The cuts of the remaining pairs are single goods. They are worth at most $H$ to everybody, and everybody meets the floor, so these cuts are always accepted.

\paragraph{The matching problem.} Let $a_h$ be the number of remaining agents with the row $h$, and $a=\sum_ha_h$. So $2a$ goods remain. If $a=0$, nothing is left to do. Otherwise draw a graph with the remaining goods as vertices. For every row $h$ and every pair of goods that is worth at least $\theta_h$ to this row, draw an edge of color $h$. Two goods may be joined by edges of several colors. We ask for a perfect matching with exactly $a_h$ edges of each color $h$. Its edges of color $h$ can be given to the agents with row $h$ in any order.

\subsection{Part 1: a fixed number of rows}

\paragraph{A polynomial that tells whether the matching exists.} Choose a prime $q$ between $4N$ and $8N$. It exists by Bertrand's postulate, and trial division finds it. We compute in the field $\mathbb F_q$ with $q$ elements. Take one variable $\xi_e$ for every edge $e$ of the graph and one variable $\zeta_h$ for every color $h$. Number the remaining goods. For $u<u'$ let the entry of a matrix in row $u$ and column $u'$ be
\[
 \sum_{e\text{ joins }u\text{ and }u'}\xi_e\,\zeta_{h(e)} ,
\]
where $h(e)$ is the color of $e$, and let the matrix be skew-symmetric. Its Pfaffian is a sum with one term for every perfect matching of the colored graph. The term is, up to the sign, the product of $\xi_e\zeta_{h(e)}$ over the edges $e$ of the matching. So the coefficient of $\prod_h\zeta_h^{a_h}$ is a polynomial in the variables $\xi_e$. Different matchings give different products of the $\xi_e$, and every coefficient is $1$ or $-1$. So this polynomial is zero exactly if the matching that we ask for does not exist.

\paragraph{The random test.} The degree of the polynomial is at most $N$. Choose every $\xi_e$ at random in $\mathbb F_q$, independently and uniformly. A nonzero polynomial of degree at most $N$ then has a nonzero value with probability at least
\[
 1-\frac Nq>\frac34
\]
by the Schwartz--Zippel lemma \citep[Lemma~A.25 of the draft]{AroraBarak}. The zero polynomial always gives zero. So a wrong yes never occurs.

\paragraph{How the coefficient is computed.} After the random choice only the variables $\zeta_h$ remain. We compute the Pfaffian for all values of $(\zeta_h)_h$ in the grid $\{0,1,\dots,N\}^d$ and recover the coefficient by interpolation, one variable after the other. The degree in each $\zeta_h$ is at most $N$, and the $N+1$ grid values are different in $\mathbb F_q$. So the interpolation is exact. For fixed $d$ the grid has polynomial size.

One Pfaffian is computed by elimination in blocks of size two. We move a nonzero entry into the first $2\times2$ block by exchanging rows and the same columns, and we keep track of the sign. We multiply by this entry and continue with the Schur complement of the block, which is again skew-symmetric. If the remaining matrix is zero and not empty, the Pfaffian is zero. All numbers have polynomial length.

\paragraph{The decision.} Run this test for each of the polynomially many choices of fixed bundles, and answer yes if one of the tests does. On a no-instance the answer is never yes. On a yes-instance at least one choice is right, and its test answers yes with probability above $\frac34$. So the problem is in RP.

\paragraph{The search.} To recover a matching, take a successful choice of the fixed bundles. Pick any good $u$ that is not yet matched. For each colored edge at $u$ whose color is still needed, remove its two endpoints, lower the number for this color by one, and apply the same test to what remains. Keep the first edge for which the test says yes, and repeat. If the current problem has a solution, at least one edge at $u$ belongs to a solution. A yes of the test is always correct, so the edge that is kept can always be completed.

There are polynomially many tests. Each test is repeated with fresh random choices, and it says yes if one of its repetitions does. By the union bound a logarithmic number of repetitions makes the total failure probability as small as wanted. At the end we check the allocation exactly.

\subsection{Part 2: one common row with few exceptions}

Choose the fixed bundles as in Section~\ref{sec:except}. At most $k$ of the remaining agents have a row different from the common one. We also go through all possibilities for their pairs, which must be disjoint and good enough in the sense of Section~\ref{sec:except}. For fixed $k$ there are polynomially many.

All other remaining agents have the same row $h$ and the same number $\theta_h$. So we must divide the remaining goods into pairs that are worth at least $\theta_h$ each. Sort these goods by their value in row $h$. Pair the least valuable good with the most valuable one, the second least with the second most, and so on.

\paragraph{This works whenever some division works.} Let $u$ be the least and $u'$ the most valuable good, and suppose that in a working division $u$ has the partner $o$ and $u'$ has another partner $o'$. Replace these two pairs by $\{u,u'\}$ and $\{o,o'\}$. Since $u'$ is worth at least as much as $o$, and $o'$ at least as much as $u$, both new pairs are worth at least as much as the old pair $\{u,o\}$. So the new division works too. Repeat this with the remaining goods.

For fixed $t$ and $k$ everything takes polynomial time, and no random choice is made. This completes the proof of Theorem~\ref{thm:few}. \qed

\begin{remark}
In part~2 the agents must have the same \emph{numbers}. The argument does not work if they only rank the goods in the same way. The instances of Theorem~\ref{thm:goods} have a common strict order and $t=1$.
\end{remark}

\begin{remark}[Top-two values; sketch of proof]\label{rem:toptwo}
The same argument works for top-two values. One has to evaluate the fixed bundles and their cuts with top-two values. Every remaining bundle is a pair, so its value and its cuts are the same as with additive values.
\end{remark}

The theorem does not give a deterministic algorithm for several rows. It does not cover an unbounded number of rows, and it says nothing about Pareto optimality.

\section{Identical valuations: model and results}\label{sec:identical}

\subsection{The model}

Up to now the agents differed, and the hardness of the decision came from these differences. If all agents have the same valuation, an EFX allocation is easy to find. Counting the EFX allocations is \#P-complete all the same, and drawing one of them nearly uniformly is hard too. This holds for goods and for chores. In this section and the next four the letters get new meanings once more.

There are $n\ge2$ agents and a finite set of items. All agents have the same additive valuation $v$, and the value of every item is a positive integer. For chores $v$ is the cost. The input lists one row for every agent, so $n$ is at most the input length. Agents are labeled, and items of equal value are distinct objects. For a bundle $S$ let
\[
 \tau(S)=v(S)-\min_{g\in S}v(g)\quad(S\ne\varnothing),\qquad\tau(\varnothing)=0 .
\]
This is the value of $S$ after the deletion of its least valuable item. We call it the \emph{trimmed value} of $S$.

\paragraph{Goods and chores have the same EFX allocations.} For chores the EFX conditions are $\tau(A_i)\le v(A_j)$ for all $i,j$. For goods they are $v(A_i)\ge\tau(A_j)$ for all $i,j$. Both lists say the same:
\begin{equation}\label{eq:identical}
 \max_i\tau(A_i)\le\min_jv(A_j).
\end{equation}

\paragraph{Finding one EFX allocation is easy.} Give the items in nonincreasing order of their values, each to an agent whose bundle is worth least at that moment. This is the algorithm of \citet[Theorem~B.1]{PR} for equal valuations. The last item of an agent is then a least valuable item of her bundle. Before she received it, her bundle was worth at most as much as every other bundle, and the other bundles never lose value later. This gives~\eqref{eq:identical}.

\paragraph{Pareto optimality adds nothing.} An allocation is \emph{fractionally Pareto optimal} if no other allocation, even one that divides items, is at least as good for everybody and better for somebody. Here the values of all agents always add up to the same number, the value of all items. So nobody can gain unless somebody loses. Hence every complete allocation is fractionally Pareto optimal, and so also Pareto optimal. The counting and sampling problems do not change if this property is required in addition.

\paragraph{Approximate counting and sampling.} An algorithm approximates a count $F$ \emph{within a factor} $\gamma\ge1$ if its output $F^*$ satisfies
\[
 F/\gamma\le F^*\le\gamma F
\]
with probability at least $3/4$. An FPRAS (fully polynomial randomized approximation scheme) is a randomized algorithm that, for every rational $\varepsilon\in(0,1)$, returns $F^*$ with $(1-\varepsilon)F\le F^*\le(1+\varepsilon)F$ with probability at least $3/4$, in time polynomial in the input length and $1/\varepsilon$. The \emph{total variation distance} of two distributions is the largest difference of the probabilities that they give to one event. We say that an algorithm \emph{samples with the error} $\eta$ if the distribution of its output is within total variation distance $\eta$ of the uniform distribution on the complete EFX allocations.

\subsection{Statements}

\begin{theorem}[Exact counting]\label{thm:idcount}
Counting the complete EFX allocations is \#P-complete under polynomial-time metric reductions even if all agents have the same positive additive valuation. This holds for every fixed number $n\ge2$ of agents. If the number of agents is part of the input, it holds even with polynomially bounded values, and hence with values written in unary. The same is true for goods, for chores, and if only fractionally Pareto optimal allocations are counted.
\end{theorem}

For fixed $n$ the values in the reduction are exponentially large. This is necessary unless every problem in \#P can be solved in polynomial time, since for fixed $n$ there is a pseudo-polynomial algorithm (Proposition~\ref{prop:tractable}).

\begin{theorem}[Approximate counting]\label{thm:idapprox}
Unless $\mathrm{RP}=\NP$, the following holds for agents with the same positive additive valuation.
\begin{enumerate}
\item There is no FPRAS for the number of complete EFX allocations, even for two agents.
\item More generally, no randomized polynomial-time algorithm approximates this number within any fixed factor $\gamma\ge1$.
\end{enumerate}
Both statements hold for every fixed $n\ge2$ with values written in binary. They also hold with polynomially bounded values if $n$ is part of the input.
\end{theorem}

\begin{theorem}[Nearly uniform sampling]\label{thm:idsample}
Fix any $\eta$ with $0\le\eta<1$. Unless $\mathrm{RP}=\NP$, no polynomial-time algorithm samples with the error $\eta$ from the complete EFX allocations of agents with the same positive additive valuation. This holds for every fixed $n\ge2$ with values written in binary, and with polynomially bounded values if $n$ is part of the input. It holds for goods and for chores, with or without fractional Pareto optimality.
\end{theorem}

\begin{proposition}[Two cases in which the count can be computed]\label{prop:tractable}
Let the values or costs be additive and positive.
\begin{enumerate}
\item For a fixed number of agents with the same integer valuation, the number of complete EFX allocations can be computed in pseudo-polynomial time.
\item Agents may now differ, and the numbers may be rational. Fix the number $d$ of different rows and the number $\beta$ of kinds of items, where two items are of the same kind if they have the same value for each agent. Then the number of complete EFX allocations can be computed in polynomial time, for goods and for chores.
\end{enumerate}
In particular, the count is computed in polynomial time for identical agents with a fixed number of different item values, however large these values are.
\end{proposition}

\paragraph{The idea.} \citet[Section~3, Lemma~3.2 and Theorem~3.3]{NeohTeh} show that counting the EFX allocations of goods is \#P-complete. They add goods of value zero and read the number that they need off the dominant term of the count. For identical valuations they determine the least possible number of EFX allocations, which is $n!$ for $m\ge n$ \citep[Theorem~3.13]{NeohTeh}; they do not treat the complexity of counting in this case.

We use this technique for identical agents and strictly positive values. Items of value zero are not available here. We add many small items of value one instead. They can be spread evenly only if all bundles had exactly the same value before. So the count is dominated by the allocations in which the original items are divided into equal bundles. It is hard to count such divisions, and it is already hard to tell whether one exists.

Added goods of positive value were used in the same way for agents with capped demand in Part~IV of \citet[Theorem~IV.46.3]{Atashbar11}, and the passage from a target sum to half of the total is that of Part~VI (Theorem~VI.73.2 there).

\section{Identical valuations: reading off the equal divisions}\label{sec:amplify}

\subsection{The construction}

Let $m\ge1$ \emph{base} items have the positive integer values $w_1,\dots,w_m$. An \emph{equal division} gives them to the $n$ labeled agents such that all bundles have the same value. Let $E$ be the number of equal divisions. We want to read $E$ off the number of EFX allocations of an enlarged instance. Fix an integer $k\ge1$ and let
\[
 C=k+2 .
\]
The enlarged instance has $m$ \emph{scaled} items with the values $Cw_1,\dots,Cw_m$, and $k$ further distinct \emph{unit} items with the value $1$ each. In an allocation of the enlarged instance let $L_i$ be the value of the scaled items of agent $i$ and $x_i$ the number of her unit items. So her bundle is worth $L_i+x_i$, and $\sum_ix_i=k$.

\begin{lemma}[Dominant term]\label{lem:dominant}
Let $q=\lfloor k/n\rfloor$, $r=k-nq$ and
\[
 f_n(k)=\binom nr\,\frac{k!}{((q+1)!)^r\,(q!)^{n-r}} .
\]
The number $F$ of EFX allocations of the enlarged instance satisfies
\begin{equation}\label{eq:dominant}
 F=f_n(k)\,E+R,\qquad 0\le R\le n^m(n-1)^k .
\end{equation}
Moreover $f_n(k)\ge n^k/(k+1)^n$.
\end{lemma}

\begin{proof}
The number $f_n(k)$ counts the ways to give the $k$ distinct unit items to the $n$ agents as evenly as possible: $r$ agents get $q+1$ of them and the others get $q$.

\emph{The scaled items are divided equally.} Then all $L_i$ agree. We show that the allocation is EFX exactly if the numbers $x_i$ differ by at most one. Suppose that the largest of them exceeds the smallest by two or more. The agent with the largest number has a unit item, so the trimmed value of her bundle is $L_i+x_i-1$. This is more than the value of the bundle with the smallest number, and~\eqref{eq:identical} fails. Suppose now that the numbers differ by at most one. A bundle with a unit item has the trimmed value $L_i+x_i-1$, which is at most the value of every bundle. A bundle without unit items has a trimmed value of at most $L_i$, which is also at most the value of every bundle. So~\eqref{eq:identical} holds. Each of the $E$ equal divisions therefore extends to an EFX allocation in exactly $f_n(k)$ ways. This is the first term of~\eqref{eq:dominant}.

\emph{The scaled items are not divided equally.} Let $j$ be an agent for whom $L_j$ is smallest, and $i$ an agent with $L_i>L_j$. All $L$ are multiples of $C$, so $L_i\ge L_j+C$. If agent $i$ had a unit item, the trimmed value of her bundle would be
\[
 L_i+x_i-1\ge L_i>L_j+k\ge L_j+x_j ,
\]
and the allocation would not be EFX. So in an EFX allocation all unit items are with the agents for whom $L$ is smallest, and there are at most $n-1$ of these. This leaves at most $(n-1)^k$ ways to place the unit items. There are at most $n^m$ divisions of the scaled items. This gives the bound on $R$.

\emph{The size of $f_n(k)$.} There are $n^k$ ways to give the unit items to the agents, and at most $(k+1)^n$ vectors $(x_1,\dots,x_n)$. So some vector occurs in at least $n^k/(k+1)^n$ ways. The number of ways for one vector is $k!/(x_1!\cdots x_n!)$. It is largest if the $x_i$ differ by at most one: otherwise moving one item from an agent to another who has at least two fewer increases it strictly. And $f_n(k)$ is at least the number of ways for one such vector.
\end{proof}

\subsection{The choice of the number of unit items}

Let
\begin{equation}\label{eq:k}
 k=16\,n^2(m+n+1)^2 .
\end{equation}
This number is polynomial in $n$ and $m$. It is so large that the first term in~\eqref{eq:dominant} dominates:
\begin{equation}\label{eq:gap}
 f_n(k)>4\,n^m(n-1)^k .
\end{equation}

\paragraph{Why \eqref{eq:gap} holds.} Let $\kappa=m+n+1$, so $\kappa\ge4$ and $k=16n^2\kappa^2$. All logarithms are natural. We collect four estimates:
\begin{gather*}
 k+1\le17n^2\kappa^2,\quad\text{hence}\quad\log(k+1)\le3+4\kappa\ \text{ and }\ n\log(k+1)\le3\kappa+4\kappa^2,\\
 m\log n\le\kappa^2,\qquad \log\frac n{n-1}\ge\frac1n,\qquad \frac kn=16n\kappa^2\ge32\kappa^2 .
\end{gather*}
By Lemma~\ref{lem:dominant}, $f_n(k)$ divided by $n^m(n-1)^k$ is at least $n^k/\bigl((k+1)^nn^m(n-1)^k\bigr)$. The logarithm of this bound is
\[
 k\log\frac n{n-1}-n\log(k+1)-m\log n\ \ge\ 32\kappa^2-(3\kappa+4\kappa^2)-\kappa^2\ =\ 27\kappa^2-3\kappa\ >\ \log4 .
\]

\paragraph{A larger gap.} The gap can be made larger than any fixed constant. Let $c\ge1$ be an integer and use $ck$ unit items instead of $k$, with $C=ck+2$. Since $\log c\le c$, we have $n\log(ck+1)\le c\kappa+3\kappa+4\kappa^2$, and $ck/n\ge32c\kappa^2$. Hence
\begin{equation}\label{eq:largergap}
 \log\frac{f_n(ck)}{n^m(n-1)^{ck}}\ \ge\ 32c\kappa^2-c\kappa-3\kappa-5\kappa^2\ \ge\ 20c\kappa^2\ \ge\ 320c .
\end{equation}

\paragraph{Reading off $E$.} By \eqref{eq:dominant} and \eqref{eq:gap} we have $0\le R<f_n(k)/4$. So
\begin{equation}\label{eq:readoff}
 E=\left\lfloor\frac F{f_n(k)}\right\rfloor .
\end{equation}
One exact count of EFX allocations therefore gives the number of equal divisions. All numbers involved have polynomial length. This is a metric reduction and not a parsimonious one.

\section{Identical valuations: exact counting}\label{sec:idexact}

This section proves Theorem~\ref{thm:idcount}. By~\eqref{eq:readoff} it is enough to show that counting equal divisions is hard. For two agents we count the subsets with half of the total sum. For many agents and small numbers we return to the perfect matchings of a bipartite graph.

\subsection{Two agents}

An equal division for two agents is determined by the bundle of agent~$1$. So $E$ is the number of subsets of the base items whose sum is half of the total. By Section~\ref{sec:count} the following is known. Given positive integers with the sum $s>0$ and a target $r\in[0,s]$, one adds the two numbers $2s-r$ and $s+r$. Then the number of subsets with half of the total sum is exactly twice the number of solutions of the given instance of \#SUBSET SUM. If the target is negative or larger than $s$, the count is zero and nothing has to be asked.

We apply Lemma~\ref{lem:dominant} with $n=2$ to these numbers, count the EFX allocations of the enlarged instance, read off $E$ by~\eqref{eq:readoff}, and divide by two. This is a metric reduction from \#SUBSET SUM. So the count is \#P-hard for $n=2$.

\subsection{A fixed number of agents above two}\label{sec:giantid}

Let $n>2$ be fixed. Take an instance for two agents and add $n-2$ distinct \emph{large} items of the same value $\Gamma$, where $\Gamma$ is larger than the total value of all items of the given instance.

In every EFX allocation each large item is alone in its bundle. To see this, note that some agent has no large item, because there are only $n-2$ of them. Her bundle is worth less than $\Gamma$. A bundle with a large item and any further item has a trimmed value of at least $\Gamma$. This would violate~\eqref{eq:identical}.

So $n-2$ agents have one large item each, and the two other agents share the given instance. The trimmed value of a single large item is zero, and the trimmed values of the two other bundles are below $\Gamma$. So only the conditions between the two other agents are left, and these are the conditions of the instance for two agents. The large items can be given to different agents in $n!/2$ ways. Hence the new number of EFX allocations is $n!/2$ times the old one. We divide by this known number.

\subsection{Many agents and small values}

Let a bipartite graph with $s$ vertices on each side and $M$ edges be given. As in Section~\ref{sec:graphlists} we assume that every vertex has an edge and that $M\ge2$. We build an instance with $n=M$ agents and $4M$ base items.

\paragraph{Three classes of vertices.} Let $U$ and $V$ be the two sides of the graph, and let $W$ be a copy of $U$. An edge between $a\in U$ and $b\in V$ becomes a triple: the vertex $a$, the vertex $b$ and the copy of $a$ in $W$. A perfect matching of the graph is the same as a set of triples that contains every vertex of the three classes exactly once. The degree $\deg(v)$ of a vertex is the number of triples that contain it.

\paragraph{Items.} For every triple there is one \emph{marker}. For every vertex $v$ of the three classes there are one \emph{real token} and $\deg(v)-1$ \emph{spare tokens}. So each class has $M$ tokens, and there are $4M$ items. Each item is written with eight digits:
\begin{itemize}
\item \emph{Four digits for the kind.} A marker has the digits $1,0,0,0$. A token of the class $U$, $V$ or $W$ has $0,1,0,0$, or $0,0,1,0$, or $0,0,0,1$.
\item \emph{Three digits for the vertices}, one for each class. A token of the vertex with the number $j$ has $j$ in the digit of its class and zero in the two others. The marker of the triple with the numbers $a,b,a$ has $s-a,\,s-b,\,s-a$.
\item \emph{One flag.} A spare token has the flag $3$. Real tokens of the classes $U$, $V$, $W$ have the flags $4$, $5$, $0$. A marker has the flag $0$.
\end{itemize}
The digits $u_0,\dots,u_7$ stand for the number $\sum_ju_jb^j$ with the radix $b=1+M\max(s,9)$. The sum of one digit over all items is smaller than $b$, so no carry occurs in any sum. The \emph{target} has the digits
\[
 1,1,1,1;\quad s,s,s;\quad 9 .
\]

\paragraph{The total is $M$ times the target.} For the first seven digits this follows by counting the triples at each vertex. The flags have the total $9M+s(1+2-3)=9M$, since a real token differs from a spare one by $1$, $2$ and $-3$ in the three classes.

\paragraph{The equal divisions.} In an equal division among $M$ agents every bundle has the target as its sum. The first four digits say that it has one marker and one token of each class. The next three digits say that the tokens belong to the three vertices of the marker. The flag says that either all three tokens are real or all three are spare, since no proper nonempty part of the numbers $1,2,-3$ has the sum zero. Every vertex has one real token. So the triples with real tokens contain every vertex exactly once, and they give a perfect matching.

Conversely, let a perfect matching be given. Its triples get the real tokens. At every vertex $v$ the spare tokens go to the other $\deg(v)-1$ triples, in $(\deg(v)-1)!$ ways. The $M$ markers can be given to the $M$ agents in $M!$ ways. If the graph has $K$ perfect matchings, then
\[
 E=M!\,\prod_v(\deg(v)-1)!\;K ,
\]
where the product is over the vertices of all three classes.

\paragraph{The size of the numbers.} All values are less than $b^8$, and there are eight digits for every graph. So the values are polynomially bounded. This remains true after the construction of Section~\ref{sec:amplify} with $n=M$ and $m=4M$, since $k$ and $C$ are polynomial.

\begin{proof}[Proof of Theorem~\ref{thm:idcount}]
Counting the perfect matchings of a bipartite graph is \#P-complete under metric reductions (Section~\ref{sec:model}). We count the EFX allocations of the enlarged instance, read off $E$, and divide by the known factor in front of $K$. This proves hardness with polynomially bounded values. The two preceding subsections prove it for every fixed $n\ge2$. The counting problem is in \#P, because every allocation is encoded in exactly one way by the list of the owners and \eqref{eq:identical} is checked in polynomial time. By~\eqref{eq:identical} goods and chores have the same EFX allocations, and every allocation is fractionally Pareto optimal.
\end{proof}

\section{Identical valuations: approximate counting and sampling}\label{sec:idapprox}

\subsection{Two decision problems}

An equal division exists for two agents exactly if the numbers can be divided into two halves of equal sum. This is PARTITION, which is NP-complete \citep[Main Theorem, problem~20]{Karp}. For many agents we use 3-PARTITION. The input is a list of $3n$ positive integers that lie strictly between $T/4$ and $T/2$ and have the sum $nT$. The question is whether they can be grouped into $n$ triples with the sum $T$ each. This problem is strongly NP-complete. See Garey and Johnson (\citeyear{GJ}, Theorem~4.4); see also \citet[proof of Theorem~4]{BLR}, who also note that the bounds $T/4$ and $T/2$ can be assumed.
In an equal division among $n$ agents every bundle has the sum $T$. By the bounds on the numbers it has exactly three items. So an equal division exists exactly if the answer is yes.

In both cases the number $F$ of EFX allocations of the enlarged instance tells the answer. If an equal division exists, then $E\ge1$ and $F\ge f_n(k)$. If none exists, then $E=0$ and
\[
 F=R\le n^m(n-1)^k .
\]
The gap~\eqref{eq:gap} separates these two cases, although both numbers are positive.

For a fixed $n>2$ we add the large items of Section~\ref{sec:giantid}. They multiply both numbers by $n!/2$ and do not change the gap.

\subsection{Approximate counting}

\begin{proof}[Proof of Theorem~\ref{thm:idapprox}]
\emph{No FPRAS.} Run an FPRAS with $\varepsilon=\frac14$. If an equal division exists, its output is at least $\frac34f_n(k)$ with probability at least $\frac34$. If none exists, its output is at most $\frac54\cdot\frac14f_n(k)<\frac12f_n(k)$ with probability at least $\frac34$. So a comparison with $\frac12f_n(k)$ decides PARTITION, or 3-PARTITION, with an error of at most $\frac14$.

\emph{No fixed factor.} Let an algorithm approximate within the factor $\gamma\ge1$. Use \eqref{eq:largergap} with an integer $c\ge1$ such that $320c>2\log\gamma$. With the new value of $k$ we then have
\[
 f_n(k)>\gamma^2\,n^m(n-1)^k .
\]
If an equal division exists, the output is at least $f_n(k)/\gamma$ with probability at least $\frac34$. If none exists, it is at most $\gamma n^m(n-1)^k<f_n(k)/\gamma$ with probability at least $\frac34$. So a comparison with $f_n(k)/\gamma$ decides the problem with an error of at most $\frac14$.

\emph{From a two-sided to a one-sided error.} We obtain a randomized polynomial-time algorithm that decides an NP-complete problem, and hence satisfiability of formulas, with a two-sided error. To get an algorithm without false yes answers, we look for a satisfying assignment. Let the formula have $\ell$ variables. We fix one variable after the other. At each variable we ask whether the formula with a proposed value is still satisfiable, and we keep a value for which the answer is yes. Each question is repeated with fresh randomness and decided by the majority, such that its error is at most $1/(8(\ell+1))$. There are at most $2\ell$ questions. So for a satisfiable formula we find a satisfying assignment with probability at least $\frac34$. At the end we check the assignment directly and answer yes only if it satisfies the formula. So an unsatisfiable formula is never accepted. This puts satisfiability in RP, and $\mathrm{RP}=\NP$ follows.

In the instances from PARTITION the number of agents is fixed and the values are written in binary. In those from 3-PARTITION all values are polynomially bounded, since this problem is strongly NP-complete and $k$ and $C$ are polynomial.
\end{proof}

With a deterministic algorithm in place of a randomized one, the same argument gives $\Pclass=\NP$. The theorem concerns the \emph{number} of exact EFX allocations. It does not say that an allocation which is only approximately fair is hard to find.

\subsection{Nearly uniform sampling}

\begin{proof}[Proof of Theorem~\ref{thm:idsample}]
Use \eqref{eq:largergap} with an integer $c\ge1$ such that
\[
 320c>\log\frac{1+\eta}{1-\eta} .
\]
Suppose that an equal division exists. Then $R/(f_n(k)E)<(1-\eta)/(1+\eta)$ for the new $k$. We look at the event that the scaled items are divided equally. Under the uniform distribution on the EFX allocations its probability is
\[
 \frac{f_n(k)E}{f_n(k)E+R}>\frac{1+\eta}2 .
\]
A sampler with the error $\eta$ therefore returns such an allocation with probability greater than
\[
 \frac{1+\eta}2-\eta=\frac{1-\eta}2>0 .
\]
We run the sampler and check directly whether its output is an allocation in which the scaled items are divided equally. For a fixed $n>2$ we also check that every large item is alone in its bundle, and we look at the two other bundles. If an equal division exists, this test succeeds with probability greater than $(1-\eta)/2$. If none exists, it never succeeds. A constant number of repetitions raises the probability of success to at least $\frac12$. So PARTITION, and 3-PARTITION with polynomially bounded numbers, would be in RP, and $\mathrm{RP}=\NP$ would follow. For goods and for chores the EFX allocations are the same, and all of them are fractionally Pareto optimal.
\end{proof}

The theorem concerns samples that are nearly uniform. To return one and the same EFX allocation every time is easy.

\section{Identical valuations: when the count can be computed}\label{sec:tractable}

\begin{proof}[Proof of Proposition~\ref{prop:tractable}, part~1]
The number $n$ of agents is fixed. Go through the items one by one. Store for every agent the value of her bundle so far and its least valuable item, or the remark that the bundle is empty. For each such state count the ways to reach it. Each new item goes to one of the $n$ agents, and the counts are added. At the end add the counts of all states that satisfy~\eqref{eq:identical}. The number of states is polynomial in the total value and the number of items.
\end{proof}

\citet{Deltl} studies the cheapest EFX allocation for agents with identical valuations, when giving an item to an agent has a separate cost. This is NP-hard already for two agents (Theorem~1 there), and for a fixed number of agents a dynamic program over the values of the bundles solves it in pseudo-polynomial time (Theorem~5 there). Our program for counting also uses these values, and it stores the smallest item of each bundle.

\begin{proof}[Proof of Proposition~\ref{prop:tractable}, part~2]
Let the rows be $1,\dots,d$, and let there be $\beta$ kinds of items. The \emph{composition} of a bundle says how many items of each kind it has. There are at most $(m+1)^\beta$ compositions, and the value of a bundle depends only on its composition.

\emph{Chores.} For a row $h$ let
\[
 \mu_h=\min_jc_h(A_j)
\]
be the cost of the cheapest bundle of the allocation for this row. Go through all possible vectors $(\mu_1,\dots,\mu_d)$. Each entry is the cost of a composition, so there are at most $(m+1)^{\beta d}$ of them. Fix one vector. Go through the agents one after the other and choose the composition of each bundle. Store the number of items of each kind that are left, and the set of rows $h$ for which the value $\mu_h$ has occurred. An agent with the row $h$ may receive a bundle $S$ if
\[
 c_\ell(S)\ge\mu_\ell\ \text{ for every row }\ell,\qquad\tau_h(S)\le\mu_h .
\]
Multiply the count by the number of ways to choose these items from those that are left, which is a product of binomial coefficients, one for each kind. At the end count only the cases in which no item is left and every $\mu_h$ has occurred. Then $\mu_h$ is the true minimum for each row. So each EFX allocation is counted once, for its own vector.

\emph{Goods.} Use instead the vector of the numbers
\[
 \nu_h=\max_j\tau_h(A_j).
\]
An agent with the row $h$ may receive a bundle $S$ if $\tau_\ell(S)\le\nu_\ell$ for every row $\ell$ and $v_h(S)\ge\nu_h$. Store the set of rows for which $\tau_h(S)=\nu_h$ has occurred. The rest is the same.

For fixed $d$ and $\beta$ the numbers of vectors, of states and of compositions are polynomial. This holds for rational values of any size, since values are only added and compared.
\end{proof}

\paragraph{More agents than items.} If $n\ge m$ and all values are positive, an allocation is EFX exactly when every agent has at most one item: otherwise some agent has no item and another has two. The count is then $n!/(n-m)!$. This number is also the least possible one for $m\le n$ \citep[Proposition~3.5]{NeohTeh}.

\section{Summary and scope}\label{sec:scope}

\begin{table}[ht]
\centering\small
\caption{The results. ``Hard'' means strongly NP-complete unless something else is said.}\label{tab:summary}
\begin{tabular}{p{0.44\linewidth}p{0.48\linewidth}}
\toprule
Problem and restriction & Result\\
\midrule
\multicolumn{2}{l}{\emph{Chores, positive additive costs}}\\[2pt]
Existence of an EFX allocation, at most five cost values & Hard; no FPTAS for the smallest violation unless $\Pclass=\NP$\\[2pt]
Fixed number $n\ge4$ of agents, two cost types & NP-complete, pseudo-polynomial algorithm; counting is \#P-complete\\[4pt]
\multicolumn{2}{l}{\emph{Goods, positive values, common favorite of value $H$}}\\[2pt]
EFX and the known optimum $H$, with $2N$ goods & Hard; no FPTAS for the constrained optimum unless $\Pclass=\NP$\\[2pt]
Floor $H$ given, at most $2N-1$ goods & Every allocation that meets the floor is EFX\\[2pt]
Common order, $2N$ goods, other values at least $H/3$ & A given allocation that meets the floor can be changed into an EFX one in polynomial time; hard just below $H/3$\\[2pt]
Floor $H$ at stock $2N-1$, additive or top-two, all other values near $H/2$ & Hard, with or without EFX. For top-two values and $m\le2N$, any allocation that meets the floor can be changed into an EFX one in polynomial time\\[2pt]
Number of EFX allocations that meet the floor & Strongly \#P-complete\\[2pt]
Fixed excess over $2N-1$ goods, few different rows & Randomized polynomial-time algorithm; deterministic if all but a fixed number of rows are equal\\[4pt]
\multicolumn{2}{l}{\emph{Identical positive valuations, goods or chores}}\\[2pt]
Number of EFX allocations & \#P-complete for each fixed $n\ge2$ with binary values; \#P-complete with unary values if $n$ varies\\[2pt]
Approximate counting and sampling & No approximation within a fixed factor, and no polynomial-time sampler within any fixed total variation distance $\eta<1$, unless $\mathrm{RP}=\NP$\\[2pt]
Few different rows and few kinds of items & The count is computed in polynomial time\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:summary} collects the results. They have the following limits.

\begin{itemize}
\item \emph{Two different objectives.} For chores the objective is the smallest violation of EFX. For goods it is the largest egalitarian welfare among exact EFX allocations. Neither result excludes a polynomial-time approximation scheme (PTAS) or an approximation within a constant factor.
\item \emph{Existence for goods.} The text does not answer whether every instance with additive goods has an EFX allocation. In all our instances with goods there is one.
\item \emph{Fixed number of agents.} Theorem~\ref{thm:strong} concerns a number of agents that is part of the input. It does not give strong NP-hardness for a fixed number of agents, and by Theorem~\ref{thm:fixed} this cannot hold unless $\Pclass=\NP$. Theorem~\ref{thm:goods} also has a number of agents that is part of the input.
\item \emph{Number of types.} Theorem~\ref{thm:strong} also does not give strong NP-hardness for a fixed number of types of agents. In its reduction this number grows with the universe.
\item \emph{The five values.} They depend on the instance. We do not show hardness for five fixed numbers.
\item \emph{Three agents.} Our results say nothing about chores for three agents whose costs differ.
\item \emph{Classes where existence is known.} On any class of instances for which an EFX allocation always exists, the answer to the existence problem is always yes. Finding such an allocation is a different problem. The hardness shown here does not decide any conjecture that EFX allocations exist on such a class.
\item \emph{Counting and finding.} For identical valuations an EFX allocation is easy to find. What is hard is to count all of them or to draw one nearly uniformly.
\end{itemize}

\section{Programs}\label{sec:programs}

All proofs above are written arguments. The theorems do not rest on a program. The folder \prog{code} of the repository has programs that check examples in exact integers, and further checks for the chore part in the folder \prog{code/checks}.

\subsection{Chores}

\paragraph{The reductions.} The program \prog{code/replication.py} does the following.
\begin{itemize}
\item \emph{Set Cover.} It builds two instances of Section~\ref{sec:construction} with $n=7$ agents: the example of Section~\ref{sec:example}, which has a cover, and the same example without the set $\{1,2\}$, which has none. For both it checks the values of the costs and the inequalities between the parameters. It then compares two lists: the covers with exactly $K$ sets, and the contents of $W$ with at least $D_0$ dummies and between $1$ and $K$ sets that satisfy \eqref{eq:lower}. One list is empty exactly if the other is.
\item \emph{The YES construction.} For the instance with a cover it builds the allocation of Section~\ref{sec:yes} and checks every EFX condition.
\item \emph{PARTITION.} For $n=4$ and the data $2,2$ and $2,4$ it checks the inequalities of Section~\ref{sec:fixed} and evaluates the number in \eqref{eq:count}, which is $199\,584$ for the first and $0$ for the second. By default it does not go through the allocations. With the option \prog{--weak-exhaustive} it also goes through all allocations of these two instances, grouped by the number of chores of each kind in each bundle, and finds the same two numbers. The program \prog{code/chore-fixed-count.js} does this second count in JavaScript.
\end{itemize}
For the two Set Cover instances the program does not go through all allocations. For the one without a cover it uses the steps of the proof.

\paragraph{The worked example.} The program \prog{code/worked-example.py} computes every number of Section~\ref{sec:example} and checks every EFX condition for the two allocations described there.

\paragraph{Further checks.} The inequalities between the parameters of both reductions were rechecked symbolically, and both reductions were tested by exact enumeration on small instances (Set Cover instances with up to three elements; PARTITION instances for four to six agents, including the count of allocations), in agreement with the theorems. The programs of these checks and their saved outputs are in the folder \prog{code/checks}. Its README says which instances were enumerated.

\subsection{Goods}

The program \prog{code/goods-reductions.py} builds both reductions for goods from two sources with $n=2$ and $B=4$: the lists $X=(1,1)$, $Y=(1,2)$, $Z=(1,2)$, which have a solution, and the lists $X=Z=(1,1)$, $Y=(1,3)$, which have none.

\paragraph{The stock $2N$.} Each instance of Section~\ref{sec:goodscon} has four agents and eight goods. The program checks the common order, the two given allocations and the facts \eqref{eq:XYH} and \eqref{eq:XYT}, and it goes through all $4^8=65\,536$ allocations. Table~\ref{tab:goodsruns} shows the result. In both instances $H=63\,384$.

\begin{table}[ht]
\centering
\caption{All allocations of the two instances with four agents and eight goods.}\label{tab:goodsruns}
\begin{tabular}{lrrrr}
\toprule
source & meet the floor & EFX & both & largest egalitarian welfare under EFX\\
\midrule
with a solution & 8 & 316 & 4 & 63\,384\\
without a solution & 8 & 288 & 0 & 63\,377\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{The stock $2N-1$.} Each instance of Section~\ref{sec:minstock}, with $\eta=\frac14$, has three agents and five goods. The program goes through all $3^5=243$ allocations, for additive and for top-two values. The floor is met by two allocations if the source has a solution and by none otherwise.

\paragraph{The examples of Section~\ref{sec:goodshard}.} The program \prog{code/goods-worked-example.py} computes the numbers of Section~\ref{sec:goodsexample}. It also goes through all $3^6=729$ allocations of the example with three agents and six goods: two of them meet the floor, $14$ are EFX, and none is both.

The programs do not cover Theorem~\ref{thm:band}, Theorem~\ref{thm:few} and instances with larger $n$.

\subsection{Counting}

The program \prog{code/counting-reductions.py} treats three graphs with two vertices on each side.
\begin{itemize}
\item \emph{The three-digit numbers of Section~\ref{sec:graphlists}.} For three graphs with at most four edges it counts the solutions of the three lists and compares them with $\Phi K$. It does not count allocations of goods.
\item \emph{The eight-digit numbers of Section~\ref{sec:idexact}.} For two of these graphs, each with exactly one perfect matching, it counts all equal divisions.
\item \emph{The dominant term.} For five lists of at most three items it checks the formula of Lemma~\ref{lem:dominant} with the least $k$ that satisfies \eqref{eq:gap}.
\end{itemize}
The other steps of these proofs are not covered by this program.

\section{How this work was carried out}\label{sec:how}

{\sloppy The modeling work in this paper was carried out by the author with the use of \AIsystems, along with his own AI modeling tool,
Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under
the author's direction and step-by-step guidance. The author chose the problem, directed the work at each
stage, decided which results to pursue and set the standards of verification. Under that direction the statements, their proofs, the programs and the text were obtained with these systems. The theorems are proved by written arguments. The programs check examples and are not part of the proofs.
For chores, the inequalities between the parameters were rechecked symbolically, and both reductions were tested by exact enumeration on small instances. For goods and for the counting results, small examples were enumerated exactly (Section~\ref{sec:programs}).
The author is responsible for the content
and for any errors. The results have not yet been peer reviewed.\par}

\textbf{Status of the results:} All theorems, corollaries, the lemma and the proposition are proved in this text by written arguments. Only Remark~\ref{rem:toptwo} has a sketch of a proof. The proofs use the following known results: Set Cover and PARTITION are NP-complete \citep[Main Theorem]{Karp}; Numerical Three-Dimensional Matching and 3-PARTITION are strongly NP-complete (\citealp{GJ}; see also \citealp{PathPuzzles} for the first and \citealp{BLR} for the second); \#3SAT and the counting of perfect matchings of bipartite graphs are \#P-complete \citep{AroraBarak}. The numbers in the worked examples are computed in exact integers.

\textbf{What remains open:} For chores, the text does not answer whether the smallest factor $\alpha^\star$ has a polynomial-time approximation scheme, whether the decision is strongly NP-hard for a fixed number of types of agents, or whether it is hard for costs from one fixed finite set of numbers. For goods, it does not answer whether the constrained optimum has a polynomial-time approximation scheme, or whether the randomized algorithm of Theorem~\ref{thm:few} can be made deterministic.

\textbf{Limits:} The results concern complete allocations with strictly positive values or costs, which are additive except where top-two values are named. Further limits are in Section~\ref{sec:scope}.

\textbf{Programs and saved outputs:} {\sloppy The programs and their saved outputs are in the folder \prog{code} of the repository named on the first page. The programs in Python in \prog{code} need Python~3 and no further package. Each runs in less than a minute. The exception is the option \prog{--weak-exhaustive} of \prog{code/replication.py}, which takes about ten minutes. The program in JavaScript needs Node.js. The programs in \prog{code/checks} also need a C++17 compiler and the Python package SymPy. Their README gives the running times.\par}

\textbf{Earlier work:} Theorems~\ref{thm:fixed} and~\ref{thm:count} are in Chapter~73 of Part~VI of \citet{Atashbar11}. The frame of the reduction from Set Cover is that of \citet[Section~3]{HT}. Hardness of attaining a known egalitarian optimum under EFX was shown before, with more goods, in Part~V of \citet{Atashbar11}, Theorem~V.58.2. Corollary~\ref{cor:toptwo} is contained in Chapter~78 of Part~VI there. The method of the dominant term is that of \citet{NeohTeh}, and the algebraic method for matchings is that of \citet{MVV}.

{\sloppy}
\end{document}